\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,stmaryrd}
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\usepackage{array,tabularx,booktabs,enumitem,float,graphicx}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,calc,positioning}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\leaninline}[1]{{\small\ttfamily #1}}
\hypersetup{
  bookmarksdepth=2,
  pdfauthor={Jacob Noel},
  pdftitle={Counting unlabeled graphs is \#P\unichar{8321}-complete},
  pdfsubject={Counting complexity of unlabeled graphs. 2020 Mathematics Subject Classification. Primary 68Q17, 05C30. Secondary 05E18, 68Q15.},
  pdfkeywords={Unlabeled graphs, graph enumeration, unary counting complexity,
  Burnside's lemma, combinatorial interpretation, Wilfian formulas}}
\title[Counting unlabeled graphs is $\#\mathrm{P}_1$-complete]
  {Counting unlabeled graphs is $\#\mathrm{P}_1$-complete}
\author{Jacob Noel}
\email{contact@jacob-noel.com}
\date{}
\AddToHook{cmd/@settitle/before}{\global\topskip=12pt\relax}

\colorlet{ink}{black}
\colorlet{slate}{black!87}
\colorlet{plum}{black!77}
\colorlet{muted}{black!60}
\tikzset{
  paper/.style={x=1pt,y=1pt,inner sep=0pt,outer sep=0pt,
    font=\fontsize{9.75pt}{11.7pt}\selectfont,
    text=ink,draw=ink,line cap=round,line join=round},
  edge/.style={line width=.62pt,-{Stealth[length=4.5pt,width=3.6pt]}},
  arrow/.style={edge,draw=slate},
  brace/.style={line width=.45pt,draw=slate,decorate,decoration={brace,amplitude=3pt}},
  guide/.style={line width=.48pt,draw=slate,
    -{Stealth[length=4pt,width=3.1pt]}},
  reading/.style={font=\fontsize{9pt}{10.5pt}\selectfont\itshape}
}

\begin{document}

\begin{abstract}
Let $u_n$ count the isomorphism classes of simple undirected graphs on $n$ vertices. We
prove that $1^n\mapsto u_n$ is $\#\mathrm P_1$-complete under deterministic polynomial-time
nonadaptive reductions. Membership answers Pak's question about a combinatorial
interpretation of $u_n$, while hardness makes Wilf's conjecture for this sequence equivalent
to $\#\mathrm P_1\not\subseteq\mathrm{FP}$. Both proofs use the identity term in Burnside's
sum. For hardness we exploit its separation from smaller terms to recover the incidences of
a computation from the binary digits of graph counts. For membership we exploit its size to absorb cancellation. A reflected determinant lets us
pass from fixed graphs to weighted colorings by averaging one row at a time.
The same argument gives a $\#\mathrm P$ verifier for counting unlabeled graphs whose vertex
degrees belong to a prescribed set, including the case of regular graphs with the degree
supplied as input. We also prove that the first difference $u_n-u_{n-1}$, which counts
unlabeled graphs without isolated vertices, is itself $\#\mathrm P_1$-complete.

Lean proofs of Theorems~\ref{stmt:1.1} and~\ref{stmt:1.3} and their corollaries
accompany the paper (Appendix~\ref{sec:B}).
\end{abstract}
\maketitle
\tableofcontents

\Needspace{6\baselineskip}
\section{Two questions about one sequence}
\label{sec:1}

There are $2^{\binom n2}$ simple graphs on $[n]=\{1,\ldots,n\}$. Counted up to isomorphism,
they give the sequence $u_n$ (OEIS A000088~\cite{oeis}), which begins at $n=0$ with
\[
 1,\ 1,\ 2,\ 4,\ 11,\ 34,\ 156,\ 1044,\ \ldots .
\]
In 1982 Wilf~\cite[Example 3]{wilf} asked how efficiently these numbers could be computed.
His conjecture, as stated by Pak~\cite[\S{}1.2, Conjecture 1.1]{pak-icm}, is that $u_n$ has no
Wilfian formula of type (W1), that is, no algorithm computing it exactly in time polynomial
in $n$. Pak~\cite[Open Problem 4.1]{pak-interpretation} asks whether $u_n$ counts witnesses verifiable in
polynomial time.

\looseness=-1
We write $u(1^n)=u_n$, with unary input $1^n$ ($n$ ones) and binary output. Time is measured
in bit operations, and $\mathrm{FP}$ denotes the functions computable in deterministic
polynomial time. In Valiant's notation~\cite[\S{}5]{valiant}, $f\in\#\mathrm P_1$ if
$f(1^\ell)$ counts the accepting paths of a fixed nondeterministic polynomial-time Turing
machine. Equivalently, it counts \emph{witnesses}, binary strings of prescribed polynomial
length that pass a deterministic polynomial-time test (\S{}\ref{sec:6.4}). For general
binary inputs the corresponding class is $\#\mathrm P$.

A nonadaptive reduction $f\le_{\mathrm{tt}}^p g$ specifies all queries to $g$ before seeing
any replies. Forming the queries, reading the replies, and computing $f$ from them must
together take polynomial time in the input length.

\Needspace{4.2\baselineskip}
\begin{theorem}\label{stmt:1.1}
The function $u$ belongs to $\#\mathrm P_1$, and $f\le_{\mathrm{tt}}^p u$ for every
$f\in\#\mathrm P_1$. Thus $u$ is $\#\mathrm P_1$-complete.
\end{theorem}

\Needspace{4.2\baselineskip}
\begin{corollary}\label{stmt:1.2}
The following equivalences hold.
\[
 \begin{aligned}
 u\in\mathrm{FP} &\iff \#\mathrm P_1\subseteq\mathrm{FP},\\
 \text{Wilf's conjecture for unlabeled graphs} &\iff \#\mathrm P_1\not\subseteq\mathrm{FP}.
 \end{aligned}
\]
\end{corollary}

\begin{proof}
The forward implication follows from the hardness half of Theorem~\ref{stmt:1.1}. We prove
the converse independently of the membership half by counting pairs $(A,\pi)$ of a graph
on $[n]$ and one of its automorphisms. An isomorphism class with automorphism group of
order $a$ contributes $n!/a$ labeled graphs and hence $(n!/a)a=n!$ pairs. A witness
specifies the upper triangle of the adjacency matrix and a permutation, each uniquely
encoded. Checking adjacency preservation puts $n!u_n$ in $\#\mathrm P_1$, so under the
assumed inclusion we can compute this integer and divide by $n!$ in polynomial bit time.
\end{proof}

The same argument shows that $1^n\mapsto n!u_n$ is $\#\mathrm P_1$-complete, since one
query to the pair count followed by division recovers $u_n$.

\looseness=-1
A further consequence of Corollary~\ref{stmt:1.2} is that $u\in\mathrm{FP}$ would imply
$\mathrm E=\mathrm{NE}$, the equality of deterministic and nondeterministic time $2^{O(k)}$
on inputs of length $k$. Indeed, given an input $x$ to a machine for a language in
$\mathrm{NE}$, let $m$ have binary expansion $1x$. A $\#\mathrm P_1$ machine on $1^m$ can
recover $x$ and count the accepting paths of the original machine, since
$2^{O(|x|)}=m^{O(1)}$. Under the inclusion we could then test positivity deterministically
in time $2^{O(|x|)}$.

\smallskip\noindent\textit{Degree restrictions.} A natural way to count isomorphism classes
is to accept one graph in each class. For instance, Pak~\cite[Conjecture 4.4]{pak-interpretation} asks
whether counting unlabeled $k$-regular graphs belongs to $\#\mathrm P$ for each fixed $k$.
Polynomial-time canonization for graphs of bounded degree~\cite[Theorem 4.2]{babai-luks} gives
such a verifier. We guess the upper triangle of an adjacency matrix and accept if the graph
is $k$-regular and already in canonical form.

What changes when $k$ is part of the input? Booth~\cite{booth} proved that general graph
isomorphism reduces in polynomial time to isomorphism of regular graphs. Since $k<n$ for a
simple $k$-regular graph of positive order, a single algorithm computing canonical forms of
regular graphs in time polynomial in $n+k$ would put general graph isomorphism in $\mathrm
P$ by comparison of those forms.

The arithmetic of Burnside's sum gives us a different way to count. It allows the input to
specify an entire set of permitted degrees, with no restriction on the gaps between them.

\Needspace{4.2\baselineskip}
\begin{theorem}\label{stmt:1.3}
Let $S\subseteq\{0,\ldots,n-1\}$, and let $R(n,S)$ be the number of isomorphism classes of
simple graphs on $n$ vertices in which every vertex has degree in $S$. Given the $n$-bit
indicator vector of $S$, the function returning $R(n,S)$ belongs to $\#\mathrm P$.
\end{theorem}

The length of the vector specifies $n$, and bit $d$ specifies whether degree $d$ is allowed.
Different vertices may have different degrees in this common set. Taking $S=\{k\}$ or
$S=\{0,\ldots,k\}$, in each case intersected with the possible degrees, gives the following
consequence.

\Needspace{4.2\baselineskip}
\begin{corollary}\label{stmt:1.4}
Given $n$ and $k$ in unary, counting unlabeled $k$-regular graphs on $n$ vertices and
counting unlabeled graphs on $n$ vertices of maximum degree at most $k$ both belong to
$\#\mathrm P$.
\end{corollary}

Encoding $n$ and $k$ as a single unary input by the polynomial pairing of
\S{}\ref{sec:1.2} puts both counts in $\#\mathrm P_1$.
In the canonization bound the exponent depends on the degree. For each count in
Corollary~\ref{stmt:1.4} a single verifier runs in time polynomial in $n+k$ with an exponent
independent of $k$. We use canonization only when every allowed degree lies within a
constant of either $0$ or $n-1$. Theorem~\ref{stmt:1.3} needs only the existence of this absolute cutoff. In \S{}\ref{sec:12.3} we give an integer
test that chooses the verifier without knowing the cutoff.

Ikenmeyer and Pak~\cite[\S{}\S{}I.B, II.B]{ikenmeyer-pak} ask when a nonnegative difference of two
$\#\mathrm P$ functions itself belongs to $\#\mathrm P$. Consider the first difference
$u_n-u_{n-1}$. For $n\ge1$, adjoining one isolated vertex gives a bijection from the
isomorphism classes of graphs on $n-1$ vertices to those on $n$ vertices with at least one
isolated vertex. The inverse deletes any one of the isolated vertices. Since the witnesses
in Theorem~\ref{stmt:1.1} need not encode individual graphs, the bijection alone gives no
rule for discarding $u_{n-1}$ of them. Theorem~\ref{stmt:1.3} lets us count the difference
directly.

\Needspace{4.2\baselineskip}
\begin{corollary}\label{stmt:1.5}
Let $a_n$ count unlabeled graphs on $n$ vertices without isolated vertices. Then
\mbox{$a_n=u_n-u_{n-1}$} for $n\ge1$, and the function $1^n\mapsto a_n$ is $\#\mathrm P_1$-complete
under polynomial-time nonadaptive reductions.
\end{corollary}

\begin{proof}
For membership, on input $1^n$ we form the indicator vector of the positive degrees and
apply Theorem~\ref{stmt:1.3}. For hardness, summing the first differences with $a_0=u_0=1$
gives
\[
 u_n=\sum_{j=0}^n a_j .
\]
Replacing each query for $u_n$ in Theorem~\ref{stmt:1.1} by the $n+1$ queries for
$a_0,\ldots,a_n$ preserves both polynomial time and nonadaptivity.
\end{proof}

\smallskip\noindent\textit{Related work.} The restriction to a single integer as input also
arises in finite model counting. Beame, Van den Broeck, Gribkoff, and Suciu~\cite[Theorem
3.1]{beame-et-al} constructed a fixed first-order sentence with three variables for which counting
labeled models of a given size is $\#\mathrm P_1$-complete. Ku\v{z}elka~\cite[Theorems
4--5]{kuzelka} obtained further examples with unary function symbols. In each construction the
sentence specifies the rules of a computation, whereas in Theorem~\ref{stmt:1.1} every
simple graph is allowed and a query specifies only the number of vertices.

The pair count in Corollary~\ref{stmt:1.2} is a special case of Ku\v{z}elka's
automorphism-marking identity~\cite[Theorem 2]{kuzelka}. The difficulty for Pak's question is
to account for the division by $n!$ at the level of witnesses. In
\S{}\S{}\ref{sec:8}--\ref{sec:10} we construct a verifier with exactly $u_n$ accepting paths
by tracking carries in Burnside's sum.

We turn signed carries into witnesses by \emph{effective subtraction}. As Pak and
Robichaux~\cite[\S{}9.4]{pak-robichaux} observe, if $g$ counts the accepted $b$-bit words,
then $2^b-g$ counts the rejected ones. Pak and Slonim~\cite[\S{}\S{}3.1, 7.1]{pak-slonim}
combine this idea with rounding to give a combinatorial interpretation of almost all
Kronecker coefficients.

\looseness=-1
The same question can be phrased in terms of orbits. On subsets of $[n]$ the symmetric group
$S_n$ has $n+1$ orbits, one for each cardinality, whereas on subsets of $\binom{[n]}2$ it
has $u_n$ orbits, one for each isomorphism class of graphs. In both examples $n$ determines
the entire action. When the input can specify group generators by Boolean circuits, Pak and
Zhang~\cite[Theorem 7.5, Remark 7.6]{pak-zhang} exhibit an orbit count whose membership in
$\#\mathrm P$ would imply $\mathrm{NP}=\mathrm{coNP}$.

\looseness=-1
A natural witness for a graph orbit would be a distinguished representative.
Pak~\cite[\S{}4.5]{pak-interpretation} considers selecting one by symmetry breaking. In discussing Wilf's
conjecture he also cites progress on graph isomorphism as a reason to suspect that a
polynomial-time formula might exist~\cite[\S{}1.2]{pak-icm}.

\looseness=-1
Of the two choices discussed by Pak and Zhang~\cite[\S{}2.3, Theorem 7.1]{pak-zhang}, the
lexicographically least edge indicator has a simple test in $\mathrm{coNP}$, since a
relabeling producing a smaller string certifies failure. Alternatively, a graph can be
compared with a canonical form computable in quasipolynomial time. Neither bound gives a
polynomial-time verifier.

In both halves of Theorem~\ref{stmt:1.1} the main argument bypasses graph isomorphism
testing. The arithmetic of cycle lengths suffices to encode computations, and the witnesses
for membership need only agree in \emph{number} with the graph orbits. At order three, for
example, two different cycle types supply fractions of a single witness (\S{}\ref{sec:1.3}).

\Needspace{4\baselineskip}
\subsection{Two uses of the identity permutation}
\label{sec:1.1}

Counting the pairs in Corollary~\ref{stmt:1.2} by fixing the permutation first gives
Burnside's formula. The identity fixes every graph, whereas a transposition of $a,b$ fixes
precisely those graphs in which $a$ and $b$ have the same neighbors outside $\{a,b\}$. Each
of the other $n-2$ vertices therefore costs one independent edge choice. Writing $I_n$ for
the identity contribution, we obtain
\[
 I_n=\frac{2^{\binom n2}}{n!},\qquad
 u_n=I_n\left(1+\binom n2 2^{-(n-2)}+\cdots\right).
\]
Each extra vertex halves the relative contribution of a given transposition, even as it
multiplies $I_n$ by $2^n/(n+1)$. We use this separation to recover the smaller contributions
in blocks of binary digits. In the other direction, the size of $I_n$ gives us enough
witnesses to absorb cancellation in the membership proof.

\Needspace{4\baselineskip}
\subsection{Recovering information from graph counts}
\label{sec:1.2}

Two distinct cycles of lengths $a,b$ give $\gcd(a,b)$ orbits on the edges joining them. If
we assign distinct primes $p_1,\ldots,p_d$ to the elements of $[d]$ and represent a subset
$A$ by $p_A=\prod_{i\in A}p_i$, then
\[
 \gcd(p_A,p_B)=p_{A\cap B}.
\]
Thus cycles of lengths $p_1p_2$ and $p_2p_3$ give $p_2$ orbits, while lengths $p_1p_2$ and
$p_3p_4$ give just one. The exponent in a count of fixed graphs can therefore record whether
two edges meet.

We record successive machine configurations in the rows of a square array, giving each row
and each column a point. The points come with no order. To force an order on both axes, we
mark the diagonal and compare signs locally (Figure~\ref{fig:6.1}). A row and a column
specify a tile, and a triple of points can compare two neighboring tiles
(Figure~\ref{fig:6.2}). We represent the points, pairs, and triples by products of primes.

How can we single out the desired cycles by varying only the number of vertices? Adding a
fixed vertex gives one independent choice per old cycle, since its edges to that cycle must
be all present or all absent. Varying the order of the graph then separates contributions by
the number of cycles. Once we can bound this number, we repeat the argument with a long
cycle whose length tests many divisibilities at once.

\Needspace{34\baselineskip}
Write $F(N,C)$ for the part of Burnside's sum from permutations of $N$ vertices with at most
$C$ cycles, and $\mathcal T(d,\eta)$ for the number of labelings on a ground set of size $d$
with prescribed incidence statistics $\eta$ (\S{}\ref{sec:5}). To query either table in
unary we encode a tuple by a single integer. Iterating the pairing
$(a,b)\mapsto\binom{a+b+1}{2}+b$ has polynomial growth for each fixed tuple length. For $F$
the reply is the integer $N!F(N,C)$, from which we recover the rational value by division.

We plan the queries from left to right in~\eqref{eq:1.1} and decode the replies in
reverse order. Figure~\ref{fig:1.1} shows the data at each stage.
\begin{equation}\label{eq:1.1}
 f\ \le_{\mathrm{tt}}^p\ \mathcal T\ \le_{\mathrm{tt}}^p\ F\
 \le_{\mathrm{tt}}^p\ u .
\end{equation}

\begin{figure}[H]
\centering
\begin{tikzpicture}[
  x=1pt,y=1pt,inner sep=0pt,outer sep=0pt,
  line cap=round,line join=round,
  font=\fontsize{10.95pt}{12.5pt}\selectfont,
  heading/.style={font=\fontsize{10.95pt}{12.5pt}\selectfont\scshape},
  operation/.style={text=black!86,font=\fontsize{9.75pt}{11.3pt}\selectfont\itshape},
  reference/.style={text=black!72,font=\fontsize{9.75pt}{11.3pt}\selectfont},
  flow/.style={draw=black!87,line width=.62pt,
    -{Stealth[length=4.5pt,width=3.6pt]}}
]
  % Read the left column down, the right column up. Section numbers
  % refer to the two operations on their row. F denotes the value
  % after division by N!, as in the query convention of section 1.2.
  \def\lane{143}
  \node[heading,anchor=base] at (-\lane,20) {Encoding the queries};
  \node[heading,anchor=base] at ( \lane,20) {Decoding the replies};
  \foreach \x in {-\lane,\lane}
    \draw[black!45,line width=.4pt] (\x-71,13) -- (\x+71,13);

  \node[anchor=base] at (-\lane,-3) {$1^\ell$};
  \node[anchor=base] at ( \lane,-3) {$f(1^\ell)$};
  \node[anchor=base] at (-\lane,-49) {$(2m,\eta),\quad\eta\in E_\ell$};
  \node[anchor=base] at ( \lane,-49) {$\mathcal T(2m,\eta)$};
  \node[anchor=base] at (-\lane,-95) {Cycle class sizes and totals};
  \node[anchor=base] at ( \lane,-95) {Masses indexed by gcd sums};
  \node at (-\lane,-138) {$(N,C)$};
  \node at ( \lane,-138) {$F(N,C)$};
  \node[anchor=base] at (-\lane,-187) {$n,n+1,\ldots,n'$};
  \node[anchor=base] at ( \lane,-187) {$u_n,u_{n+1},\ldots,u_{n'}$};

  % Long cycles and fixed points are the two applications of Lemma 2.1.
  \foreach \y/\secno/\encodingstep/\decodingstep in {
    -23/6/{Apply the tile tests}/{Sum and divide by $(2m)!$},
    -69/5/{Form prime products}/{Read incidences from gcds},
    -115/4/{Pad with long cycles}/{Interpolate, then read digits},
    -161/3/{Pad with fixed points}/{Interpolate by defect}}{
    \draw[flow] (-\lane,\y+13) -- (-\lane,\y-13);
    \draw[flow] ( \lane,\y-13) -- ( \lane,\y+13);
    \node[operation,anchor=base west] at (-\lane+7,\y-2.5) {\encodingstep};
    \node[operation,anchor=base east] at ( \lane-7,\y-2.5) {\decodingstep};
    \node[reference,anchor=base] at (0,\y-2.5) {\S\,\secno};
  }
  \draw[flow] (-94,-184) -- (94,-184)
    node[midway,fill=white,inner xsep=5pt,operation] {Query $u$ in one batch};
\end{tikzpicture}
\caption{Starting at $1^\ell$, we follow the left column down to a single batch of queries.
Sections~\ref{sec:3}--\ref{sec:6} follow the replies up the right column to $f(1^\ell)$.
Here $m$ is the side of the grid and $E_\ell$ lists the incidence data allowed by the
tile tests.}
\label{fig:1.1}
\end{figure}

The reductions from $\mathcal T$ to $F$ and from $F$ to $u$ both use Lemma~\ref{stmt:2.1}.
Padding with fixed points recovers the cycle bound (Proposition~\ref{stmt:3.1}), while padding with cycles of one
composite length reveals the pairwise gcd sums of whole classes of cycles
(Lemma~\ref{stmt:4.2}). These sums yield the incidence table (Lemma~\ref{stmt:5.1}). In
Theorem~\ref{stmt:6.1} a triple checks both the order of the cells and the transition
between their tiles. Section~\ref{sec:7} assembles the reduction, and
Appendix~\ref{sec:A} applies it to two weighted counts of derangements.

\smallskip\noindent\textit{Query sizes.} Grouping Burnside's sum by cycle type
(\S{}\ref{sec:2}) gives one term per partition of $n$, so we can compute $u_n$ in time
$2^{O(\sqrt n)}$. If $N_{\max}$ is the largest order queried on $1^\ell$, evaluating the
batch takes $\operatorname{poly}(\ell)\,2^{O(\sqrt{N_{\max}})}$ time. Thus
$N_{\max}=O(\log^2\ell)$ would put the source function in $\mathrm{FP}$. Unless $\#\mathrm
P_1\subseteq\mathrm{FP}$, we can choose a source function for which $N_{\max}/\log^2\ell$ is
unbounded in every reduction to $u$. Our bound in \S{}\ref{sec:7} is $N_{\max}\le\ell^{O(\xi
r^2)}$, where $m=O(\ell^\xi)$ bounds the side of the computation grid and $r$ counts the
cycle classes. We return to the gap in \S{}\ref{sec:13}.

\Needspace{34\baselineskip}
\subsection{Absorbing cancellation in a witness count}
\label{sec:1.3}

At $n=3$, the identity, transposition, and three-cycle types give
\[
 u_3=\frac86+\frac42+\frac23=4.
\]
Taking integer parts gives us three witnesses, with the fractions $1/3$ and $2/3$ together
supplying the fourth.

For any given cycle type a verifier can compute the integer part in polynomial time. To
count the remaining witnesses we must combine all the fractional parts into an integer
$C_n$. Since each fraction is less than one, $C_n$ is smaller than the number of partitions
of $n$, which is $2^{O(\sqrt n)}$. By comparison, the identity alone supplies $\lfloor
I_n\rfloor=2^{n^2/2-o(n^2)}$ witnesses.

This disparity gives us room to write $C_n$ as a signed sum with far more terms than its
value. Suppose each $b$-bit word specifies a sign $-1$, $0$, or $1$ that we can check in
polynomial time, and the signs sum to $C_n$. Provided $2^b\le\lfloor I_n\rfloor$, we can
reserve one of the identity's witnesses for each word. Replacing that witness by zero, one,
or two witnesses according to the sign changes the total by exactly $C_n$, although the
verifier sees only one word at a time.

How can we find the signs without adding up all the fractions? Think of adding a long list
of integers modulo $n!$. At each addition we can tell from the two remainders whether there
is a carry. The sum of the carries recovers the missing integer. The difficulty here is that
even the intermediate sums may be expensive to compute. We therefore allow a term to split
into several pieces before adding them back in a different order. A split can give a
negative carry, which accounts for the signs.

To choose the order of addition, we look at a simpler action of the same group. A
permutation fixes a vertex coloring precisely when each cycle is monochromatic, so we can
treat the cycles independently. For graphs, even a single edge can tie two cycles together.
In \S{}\S{}\ref{sec:9}--\ref{sec:10} we build a determinant one cycle at a time. Averaging
its rows independently gives a sum over colorings in which the cycles separate. We can track
the carries through this change of summation order using only $O(n\log n)$ bits per signed
copy.

A degree restriction complicates both ends of this argument. We have to test the degrees
of the fixed graphs, and we lose the simple formula for the identity term, since counting
all admissible graphs is itself an enumeration problem. We will group fixed graphs into
families within which we can count the admissible graphs efficiently. We must then locate
enough positions in these families to absorb the carries.

In \S{}\ref{sec:11} we mark neighbors at vertices of low degree and nonneighbors at vertices
of high degree. These marks let us describe each signed copy of a carry in a fixed fraction
of the space that \S{}\ref{sec:12} makes available from a single nearly regular degree
sequence. Readers interested in Theorem~\ref{stmt:1.1} can go from~\eqref{eq:2.1} directly
to \S{}\ref{sec:8} and finish at \S{}\ref{sec:10}.

\smallskip\noindent\textit{Conventions.} All logarithms are binary. Appendix~\ref{sec:C}
collects the notation.

\medskip
\noindent\textbf{Use of artificial intelligence.}
The author developed this work with the help of ChatGPT, Claude, and Gemini. These tools
assisted with mathematical exploration, computation, verification, drafting, and editing.

\clearpage
\part{Hardness}

\section{What an added cycle measures}
\label{sec:2}

For a partition $\lambda=(x_1,\ldots,x_c)$ let $|\lambda|$ be its sum, $\ell(\lambda)$ its
number of parts, and $b_j(\lambda)$ the multiplicity of $j$. Put
\[
 \begin{aligned}
 z_\lambda&=\prod_{j\ge1}j^{b_j(\lambda)}b_j(\lambda)!,&
 G(\lambda)&=\sum_{i<j}\gcd(x_i,x_j),\\
 H(\lambda)&=\sum_i\lfloor x_i/2\rfloor,&
 e(\lambda)&=G(\lambda)+H(\lambda).
 \end{aligned}
\]
The factor $z_\lambda$ accounts for the ways of writing the same permutation in cycle
notation. For each length $j$ we may rotate the entries of its cycles and permute those
cycles among themselves, giving the factor $j^{b_j(\lambda)}b_j(\lambda)!$. Thus
$|\lambda|!/z_\lambda$ permutations have type $\lambda$. For a permutation $\pi$ of this
type we write $e(\pi)=e(\lambda)$, and similarly for $G,H$.

To interpret $G$ and $H$, consider the action of $\pi$ on unordered pairs of vertices.
Between distinct cycles of lengths $a,b$, each orbit has length $\operatorname{lcm}(a,b)$,
so the $ab$ pairs give $\gcd(a,b)$ orbits. Within a cycle of length $a$, the orbits
correspond to the $\lfloor a/2\rfloor$ possible cyclic distances. Since we can choose
independently whether to include the edges in each of these $e(\pi)$ orbits, a permutation
of type $\lambda$ fixes $F_\lambda=2^{e(\lambda)}$ graphs. Burnside's formula now gives
\begin{equation}\label{eq:2.1}
 N!u_N=\sum_{\pi\in S_N}2^{e(\pi)}.
\end{equation}
Gessel and Li~\cite[preprint, p. 4]{gessel-li} give the same formula for the number of fixed
graphs in their account of the graph cycle index.

To see what a new cycle of length $M$ tells us about $\lambda$, separate its internal orbits
from those joining it to the old cycles. There are $\lfloor M/2\rfloor$ orbits of the first
kind and
\begin{equation}\label{eq:2.2}
 g_M(\lambda)=\sum_{x\in\lambda}\gcd(M,x)
\end{equation}
of the second, counting parts with multiplicity. If we add $t$ such cycles at once, they
contribute $E_M(t)=M\binom t2+t\lfloor M/2\rfloor$ orbits on their own vertices. The fixed
graph count therefore acquires a factor of $2^{E_M(t)+t g_M(\lambda)}$, so each unit of
$g_M$ shifts the contribution by $t$ binary places.

We cannot read off $g_M$ immediately, since the graph count at the larger order includes
permutations with fewer than $t$ copies of $M$. To compare all the contributions we allow
$C$ slots for cycles and consider the restricted sum
\begin{equation}\label{eq:2.3}
 F(N,C)=\sum_{\substack{\lambda\vdash N\\\ell(\lambda)\le C}}
 \frac{F_\lambda}{z_\lambda},\qquad F(N,N)=u_N .
\end{equation}
We fill the unused slots with zeros, which contribute neither edge orbits nor factors to
$z_\lambda$. Since the slots are unordered, each type has a unique completion. To include
empty slots in sums, write $\kappa(x,y)=\gcd(x,y)$ for positive arguments and
$\kappa(x,y)=0$ if either is zero.

\Needspace{4\baselineskip}
\subsection{Padding by equal cycles}
\label{sec:2.1}

We vary $C$ while keeping $\rho=N-MC$ fixed, so that one more slot makes room for one more
cycle of length $M$. As a reference, consider the type $M^C$ on $MC$ vertices. Adding the
new cycle to this type creates $MC$ cross orbits, whereas adding it to $\lambda$ creates
$g_M(\lambda)$. We call the difference the \emph{loss},
\[
 \delta=MC-g_M(\lambda)=\sum_{x\in\lambda}\bigl(M-\kappa(x,M)\bigr),
\]
where the sum includes empty slots. For $M=1$ the loss simply counts those slots. For larger
$M$ a nonempty slot also contributes whenever its length is not a multiple of $M$.

\Needspace{4.2\baselineskip}
\begin{lemma}[padding]\label{stmt:2.1}
Let $M\ge1$, $\rho\le0$, and $J\ge\max(M,-\rho)$ be integers. The $2J+1$ consecutive samples
\[
 \begin{gathered}
 F(MC+\rho,C),\qquad C_0\le C\le C_0+2J,\\
 C_0=256(J+1)^2
 \end{gathered}
\]
determine, for any $c\ge0$ with $N=Mc+\rho\ge0$, the sum of the terms of $F(N,c)$ with loss
$\delta$, separately for each $0\le\delta\le J$. Recovery takes polynomial bit time in the
unary parameters. In particular $J\ge Mc$ covers every loss at the target.
\end{lemma}

The samples can lie far above the target because the dependence on $C$ has a simple form.
After division by the reference contribution, all types with the same loss share a factor
$2^{-\delta C}$. The remaining factor is a polynomial of degree at most $2\delta$, which we
can recover by interpolation.

To see this, remove every copy of $M$ from a type with $C$ slots. The remaining multiset
$\nu$ of $k$ slots, including any zeros, satisfies $|\nu|=Mk+\rho$ and $\delta=Mk-g_M(\nu)$.
Restoring the $C-k$ copies of $M$ gives
\[
 \begin{aligned}
 e(\lambda)&=E_M(C-k)+(C-k)(Mk-\delta)+e(\nu),\\
 z_\lambda&=M^{C-k}(C-k)!\,z_\nu .
 \end{aligned}
\]
For fixed $k,\delta$ the possible residual multisets are independent of $C$. Denote the sum
of $2^{e(\nu)}/z_\nu$ over them by $\omega_{k,\delta}$, and write $(X)_{\underline
k}=X(X-1)\cdots(X-k+1)$ with $(X)_{\underline 0}=1$. Dividing~\eqref{eq:2.3} by the weight
of $M^C$ at order $MC$ gives
\begin{equation}\label{eq:2.4}
 \begin{aligned}
 S_C&=M^C C!\,2^{-E_M(C)}F(MC+\rho,C)\\
    &=\sum_{\delta\ge0}2^{-\delta C}P_{\delta}(C),\\
 P_{\delta}(X)&=\sum_{k\ge0}(X)_{\underline k}\,M^k2^{k\delta-E_M(k)}\omega_{k,\delta}.
 \end{aligned}
\end{equation}
To bound the degree, observe that every residual slot $x\ne M$ satisfies
\[
 x+M-2\kappa(x,M)\ge\max(1,M/2).
\]
Indeed, if $\kappa(x,M)<M$, then $\kappa(x,M)$ is at most $M/2$ and at most $x$, even for an
empty slot. Otherwise $x\ge2M$. Summing the left sides over the residual slots gives
$\rho+2\delta\le2\delta$, whence
\begin{equation}\label{eq:2.5}
 k\le 2\delta,\qquad |\nu|\le Mk\le4\delta .
\end{equation}
Thus $P_{\delta}$ has degree at most $2\delta$. The falling factorial automatically removes
all terms with $k>C$, so~\eqref{eq:2.4} holds at every admissible $C$.

\Needspace{4\baselineskip}
\subsection{The cost of residual slots}
\label{sec:2.2}

Although adjacent losses in~\eqref{eq:2.4} are separated by $C$ binary places, a coefficient
might exceed the space allotted to it, or the smaller terms might together produce a carry.
We need an estimate that handles both possibilities.

Each of the $C-k$ copies of $M$ already loses $\delta$ cross orbits. When few copies remain,
most of the loss must come from the residual slots. Their average size is at most $M$ even
though each differs from $M$. Only Appendix~\ref{sec:A} needs the bound for $G(\lambda)$,
the cross-orbit count.

\Needspace{4.2\baselineskip}
\begin{lemma}[residual loss]\label{stmt:2.2}
For either $\Delta=E_M(C)-e(\lambda)$ or $\Delta=M\binom C2-G(\lambda)$,
\begin{equation}\label{eq:2.6}
 \Delta+k/2\ge (C-k)\delta+k^2/4.
\end{equation}
\end{lemma}

\begin{proof}
Write the residual sizes as $x_1,\ldots,x_k$ and put $B=\sum_i(M-x_i)_+$. Since their total
is at most $Mk$, the deficit $B$ covers the excess above $M$, giving $2B\ge\sum_i|x_i-M|\ge
k$.

Row $i$ of the matrix $(\kappa(x_i,x_j))_{i,j}$ sums to at most $k\min(x_i,M)$. Indeed each
entry is at most $x_i$, and the sum is also at most $\sum_j x_j\le kM$. Deleting the
diagonal gives the analogous bound $(k-1)\min(x_i,M)$, since for $x_i\ge M$ the other sizes
sum to at most $kM-x_i\le(k-1)M$.

The off-diagonal entries count each cross orbit twice. The diagonal counts the internal
orbits twice with one extra unit for each odd part. Summing the row bounds with and without
the diagonal therefore gives
\[
 2e(\nu)\le k(Mk-B),\qquad 2G(\nu)\le(k-1)(Mk-B).
\]
Since $2E_M(k)\ge Mk^2-k$ and $B\ge k/2$, the residual slots alone lose at least $k^2/4-k/2$
orbits. For cross orbits alone, comparison with $M\binom k2$ gives a loss of at least
$k(k-1)/4$ for $k\ge1$, and zero for $k=0$. Adding the loss $(C-k)\delta$ against the
restored copies proves~\eqref{eq:2.6} in both cases.
\end{proof}

\Needspace{4\baselineskip}
\subsection{Reading the digits}
\label{sec:2.3}

\begin{proof}[Proof of Lemma~\ref{stmt:2.1}]
We first make the proposed digits integral. A single factor $R=(4J)!\,2^{8J^2}$ clears the
denominators for every $\delta\le J$, since $z_\nu$ divides $|\nu|!$ and~\eqref{eq:2.5}
gives both $|\nu|\le4J$ and $E_M(k)\le (Mk)^2/2\le8J^2$. In particular $RP_{\delta}(C)$ is a
nonnegative integer.

We claim that these integers are precisely the base-$2^C$ digits in
\begin{equation}\label{eq:2.7}
 \left\lfloor 2^{JC}R S_C\right\rfloor
 =\sum_{\delta=0}^J(2^C)^{J-\delta}R P_{\delta}(C).
\end{equation}
Put $A=J+1$ and $h=\log(2MC)$. We need each proposed digit to be less than $2^C$ and the
omitted tail in $2^{JC}R S_C$ to be less than one. Multiplying that tail by $2^C$ moves its
first term to the units place, so the same bound will do for each digit and for the shifted
tail.

In either calculation we multiply the contribution of a residual type in $S_C$ by $R2^{Cj}$,
with $j=\delta$ for a digit and $j=A$ for the shifted tail. In particular
$j\le\min(\delta,A)$. By~\eqref{eq:2.6} and $(C)_{\underline k}\le C^k$, the resulting
contribution is at most
\[
 \begin{aligned}
 &\frac{R}{z_\nu}(MC)^k 2^{Cj-(C-k)\delta-k^2/4+k/2}\\
 &\qquad\le \frac{R}{z_\nu}2^{k(h+A)-k^2/4}
 \le \frac{R}{z_\nu}2^{(h+A)^2}.
 \end{aligned}
\]
Here $Cj-(C-k)\delta\le kj$, and the last step completes the square. For fixed $k$, every
residual type $\nu$ has size $Mk+\rho$ and determines its own loss $\delta$. By the
permutation class formula, the sum of $1/z_\nu$ is therefore at most one even when we
include all $\delta\ge A$ in the shifted tail. Summing over $0\le k\le C$ bounds each digit
and the shifted tail by $R(C+1)2^{(h+A)^2}$.

At the sample points $256A^2\le C\le257A^2$ and $M\le J$, so $\log(C+1)\le h\le10+3\log
A\le7A$ for $A\ge2$. Since $\log R\le16J^2$, the logarithm of our bound is at most
\[
 16J^2+7A+64A^2<C.
\]
Thus every digit fits and the unshifted tail is less than one, proving~\eqref{eq:2.7}.

Dividing the digits in~\eqref{eq:2.7} by $R$ gives $2J+1$ values of each $P_{\delta}$. As
the degree is at most $2J$, we can interpolate at $c$ and recover from~\eqref{eq:2.4} the
required mass
\[
 \frac{2^{E_M(c)-\delta c}}{M^c c!}\,P_{\delta}(c).
\]
\Needspace{4\baselineskip}
The samples of $F$ have denominators dividing $(MC+\rho)!$ and values at most
$2^{\binom{MC+\rho}2}$. All factorial arguments and exponents have polynomial magnitude, and
each Lagrange basis polynomial uses at~most $2J$ linear factors and differences of sample
indices. Thus exact interpolation and evaluation take polynomial bit time.
\end{proof}

\Needspace{14\baselineskip}
\Needspace{6\baselineskip}
\section{Recovering the number of cycles}
\label{sec:3}

We first apply Lemma~\ref{stmt:2.1} with $M=1$ and $\rho=0$. The samples are then ordinary
graph counts. With one slot per vertex and $g_1(\lambda)=\ell(\lambda)$, the loss is the
familiar \emph{defect} of a permutation, the number of vertices minus the number of cycles.

\Needspace{4.2\baselineskip}
\begin{proposition}\label{stmt:3.1}
For $J\ge1$, the $2J+1$ graph counts starting at order $256(J+1)^2$ determine all $F(N,c)$
with $0\le c\le N\le J$ in polynomial bit time in $J$.
\end{proposition}

\begin{proof}
Here $S_N=u_N/I_N$. To keep just the types with at most $c$ cycles, we sum the contributions
in Lemma~\ref{stmt:2.1} over defects at least $N-c$. This gives
\begin{equation}\label{eq:3.1}
 F(N,c)=I_N\sum_{\delta=N-c}^{N}2^{-\delta N}P_{\delta}(N).
\end{equation}
The interpolated polynomials serve every target $N\le J$.
\end{proof}

\filbreak
\smallskip\noindent\textit{Why interpolate?} At defect one only a transposition is possible,
giving the term $4\binom C2\,2^{-C}$ in~\eqref{eq:2.4} that we saw in \S{}\ref{sec:1.1}. At
defect two we must allow for both a three-cycle and a pair of disjoint transpositions. On
three chosen vertices there are two three-cycles, each fixing two graphs, while on four
chosen vertices there are three pairs of disjoint transpositions, each fixing sixteen
graphs. Substituting in~\eqref{eq:2.4} gives
\[
 P_2(X)=32\binom X3+192\binom X4 .
\]
Both contributions enter a single digit. By varying the order we can separate the two
binomial terms and evaluate their sum even at an order where the digits overlap. For
instance, the five samples in Lemma~\ref{stmt:2.1} with $J=2$ determine $P_2(3)$
(Figure~\ref{fig:3.1}). At that order the term for two transpositions vanishes, leaving the
three-cycle contribution from \S{}\ref{sec:1.3}.

\begin{figure}[H]
\centering
\scalebox{1.12}{%
\begin{tikzpicture}[paper]
  \node[reading,anchor=west] at (1,125) {Normalize and take the floor};
  \node at (127,125) {$u_C$};
  \draw[arrow] (138,125)--(152,125);
  \node[anchor=west] at (156,125) {$\lfloor 2^{2C}R\,u_C/I_C\rfloor$};
  \foreach \d/\x in {0/65,1/125,2/185}
    \node at (\x,105) {$\delta=\d$};
  \foreach \i in {0,...,4} {
    \begin{scope}[shift={(0,{90-16*\i})}]
      \node at (10,0) {$u_{C_{\i}}$};
      \draw[arrow] (22,0)--(32,0);
      \fill[plum!8] (155,-7) rectangle (215,7);
      \draw[draw=muted!85,line width=.42pt] (35,-7) rectangle (215,7)
        (95,-7)--(95,7) (155,-7)--(155,7);
      \node at (65,0) {$R$};
      \node at (125,0) {$RP_1(C_{\i})$};
      \node[text=plum] at (185,0) {$RP_2(C_{\i})$};
    \end{scope}
  }
  \draw[edge,draw=plum] (185,16.5)--(185,0.5);
  \node[reading,text=plum,anchor=east] at (176,9.3) {Divide by $R$ and interpolate};
  \node at (185,-9) {$P_2(3)=32$};
  \node at (54,-9) {$\displaystyle I_3\,2^{-6}\cdot32=\frac23$};
  \draw[arrow] (153,-9)--(97,-9);
\end{tikzpicture}%
}
\caption{At each order $C_i=2304+i$,~\eqref{eq:2.7} separates the three defects into
base-$2^{C_i}$ digits. Reading down the last column gives the five values needed to
\mbox{interpolate~$P_2$}.}
\label{fig:3.1}
\end{figure}

\Needspace{6\baselineskip}
\section{Separating classes of cycles}
\label{sec:4}

With a bound on the number of cycles available, we can use padding again to force the cycles
into prescribed classes. The aim is to recover the gcd sum for every pair of classes from
the single exponent that counts all edge orbits.

Fix $r\ge1$ and let $\mu_i$ be a partition of $s_i$ into $k_i$ parts of size at least two.
We distinguish the $r$ classes even when their sizes and totals agree. Write
\[
 G_{ii}=G(\mu_i),\qquad
 G_{ij}=\sum_{x\in\mu_i,\ y\in\mu_j}\gcd(x,y)\quad(i<j).
\]
We index the cells of a table by the class sizes $k=(k_i)$, the totals $s=(s_i)$, and the
upper triangle $(G_{ij})_{i\le j}$. The mass of a cell is
\begin{equation}\label{eq:4.1}
 \sum_{(\mu_1,\ldots,\mu_r)\ \text{in the cell}}
 \ \prod_{i=1}^r\frac{1}{z_{\mu_i}}.
\end{equation}
Within a union of classes, the gcd sum is the sum of the corresponding upper triangular
entries, each taken once.

\Needspace{4\baselineskip}
\subsection{Two primes for an upper triangle}
\label{sec:4.1}

The gcd of two numbers takes the smaller exponent of each prime. To make it record
\emph{both} class indices, we use two primes whose exponents vary in opposite directions.
The increasing exponent records the earlier index and the decreasing one the later index.

Put $B=\max(2,s_1,\ldots,s_r)$ and $L=4rB^2$. Take $p$ and then $q$ to be the least primes
satisfying the respective bounds
\begin{equation}\label{eq:4.2}
 p>L^2,\qquad q>p^{r+1},\qquad M=L(pq)^r,\qquad w_i=Lp^{i-1}q^{r-i}.
\end{equation}
We multiply each part of class $i$ by its marker $w_i$. For any two classes with $i\le j$,
the common multiplier is $\gcd(w_i,w_j)=Lp^{i-1}q^{r-j}$.

For instance, with three classes the common multipliers divided by $L$ form the array
\[
 \begin{pmatrix}
 q^2&q&1\\
 &pq&p\\
 &&p^2
 \end{pmatrix}.
\]
Its diagonal gives the markers divided by $L$. The power of $q$ identifies a column and the
power of $p$ a row within it.

\Needspace{4.2\baselineskip}
\begin{lemma}[reading in two bases]\label{stmt:4.1}
The integer $\sum_{a,b=0}^r c_{ab}p^a q^b$ determines every integer coefficient $0\le c_{ab}<p$.
\end{lemma}

\begin{proof}
For each $b$ the sum $\sum_{a=0}^r c_{ab}p^a$ is less than $p^{r+1}<q$, so it is the digit
in position $b$ in base $q$. Its digits in base $p$ are the coefficients $c_{ab}$.
\end{proof}

\smallskip\noindent\textit{Finding primes.} For use here and in \S{}\ref{sec:5}, we recall
an elementary lower bound on the number $\pi(Y)$ of primes up to $Y$. For even $Y$, each
power of a prime $p'\le Y$ contributes at most one to the exponent of $p'$ in the central
binomial coefficient. The entire contribution of $p'$ is therefore at most $Y$, giving
\[
 2^Y/(Y+1)\le\binom Y{Y/2}\le Y^{\pi(Y)}.
\]
Taking logarithms gives $\pi(Y)=\Omega(Y/\log Y)$. Thus $\pi(2x^2)>x$ for all sufficiently
large $x$, so the first prime above $x$ is at most $2x^2$ in this range. Sieving to
successively doubled limits finds it in polynomial time in $x$. In~\eqref{eq:4.2} we obtain
$p=O(L^4)$ and $q=O(p^{2r+2})$, hence $M=L^{O(r^2)}$, polynomial in $B$ for fixed $r$.

\Needspace{4\baselineskip}
\subsection{One length for all classes}
\label{sec:4.2}

\Needspace{4.2\baselineskip}
\begin{lemma}\label{stmt:4.2}
For fixed $r$ the entire table~\eqref{eq:4.1} is recoverable from $F$ by polynomial-time
nonadaptive queries in the unary parameters.
\end{lemma}

\begin{proof}
We first allow parts of size one, then remove them by inclusion and exclusion in
\S{}\ref{sec:4.3}.

A class with $k_i>s_i$ or $k_i=0<s_i$ gives mass zero. The empty tuple has mass one in the
zero cell, so suppose $1\le K=\sum_i k_i\le rB$. For each intended part $1\le y\le B$, we
have $\gcd(w_i y,M)=w_i$ since $M/w_i$ has only the prime factors $p$ and $q$, both larger
than $B$. The total size of the scaled parts and their interaction with one new $M$-cycle
are therefore
\[
 V=\sum_i w_i s_i,\qquad g_*=\sum_i w_i k_i .
\]
The markers decrease with $i$, so $V\le w_1rB<M$.

\smallskip\noindent\textit{Forcing the classes.} We apply Lemma~\ref{stmt:2.1} with $c=K$,
$\rho=V-MK$, and $J=MK$. The mass at loss $MK-g_*$ includes exactly the partitions $\lambda$
of $V$ with at most $K$ parts satisfying
\begin{equation}\label{eq:4.3}
 \sum_{x\in\lambda}\gcd(M,x)=g_*=L\sum_i k_i p^{i-1}q^{r-i} .
\end{equation}
Each gcd on the left divides $M$, so it has the form $hp^a q^b$ with $h\mid L$ and $0\le
a,b\le r$. On either side the coefficients of $p^a q^b$ sum to at most $KL\le rBL<p$, so
Lemma~\ref{stmt:4.1} forces agreement at every position. The right side attains $KL$, which
on the left requires all $K$ parts and $h=L$ for each. Thus exactly $k_i$ parts $x$ satisfy
$\gcd(x,M)=w_i$.

\smallskip\noindent\textit{Forcing the totals.} Write the parts of class $i$ as $w_i y$ and
let $s'_i$ be the sum of their quotients $y$. We prove $s'_i=s_i$ in order, starting at
$i=1$. Canceling earlier terms in $\sum_i w_i s'_i=V$ and using $w_j\le w_i$ for $j\ge i$
gives
\[
 0\le s'_i\le\frac{\sum_{j\ge i} w_j s_j}{w_i}\le rB<p .
\]
Dividing the remaining equality by $Lp^{i-1}$ and reducing modulo $p$ leaves
$q^{r-i}s'_i\equiv q^{r-i}s_i\pmod p$. As $q$ is a unit modulo $p$ and both totals lie in
$[0,p)$, we get $s'_i=s_i$. Thus each quotient is at most $B$, and scaling gives a bijection
between the intended tuples and the types in~\eqref{eq:4.3}.

\smallskip\noindent\textit{Reading the interactions.} For $i\le j$, canceling
$\gcd(w_i,w_j)$ from the two markers leaves $q^{j-i}$ and $p^{j-i}$. Since these factors are
coprime to each other and to the quotients, the unscaled gcd sums appear as coefficients in
\begin{equation}\label{eq:4.4}
 \frac{G(\lambda)}L=\sum_{i\le j}G_{ij}\,p^{i-1}q^{r-j}.
\end{equation}
In the three-class example the units digit in base $q$ is $G_{13}+pG_{23}+p^2G_{33}$. Since
$\gcd(x,y)\le xy$ gives $G_{ij}\le B^2<p$, Lemma~\ref{stmt:4.1} recovers the whole upper
triangle. For fixed $k,s$ each cell therefore has a distinct position~\eqref{eq:4.4}.

\smallskip\noindent\textit{Reading the masses.} All scaled parts are even, so
$H(\lambda)=V/2$. Since the gcd with $M$ identifies the class, parts from different classes
cannot coincide. Hence $z_\lambda=\prod_i w_i^{k_i}z_{\mu_i}$. Multiplying the recovered
mass by $2^{-V/2}\prod_i w_i^{k_i}s_i!$ removes the internal orbit contribution and clears
the denominators. In base $2^L$ the digit at position~\eqref{eq:4.4} is
\begin{equation}\label{eq:4.5}
 \sum_{(\mu_i)\ \text{in the cell}}\ \prod_i\frac{s_i!}{z_{\mu_i}}
 \le\prod_i s_i!\le2^{rB^2}<2^L.
\end{equation}
Each summand counts tuples of permutations of the specified types, so the digits are
integers and~\eqref{eq:4.5} excludes carries. Dividing by $\prod_i s_i!$ recovers the mass
for positive parts.

\Needspace{4\baselineskip}
\subsection{Removing parts of size one}
\label{sec:4.3}

To make the statistics insensitive to inserting or deleting ones, replace each unscaled gcd
by $\gcd(x,y)-1$. Now any pair containing a one contributes zero. We obtain the resulting
matrix $G^\circ$ by subtracting $\binom{k_i}2$ on the diagonal and $k_i k_j$ off it.

Write $\mathcal M_b(k,s,G^\circ)$ for the mass with all parts at least $b$, taking
impossible entries to be zero. We know $\mathcal M_1$ and seek $\mathcal M_2$. Since $h_i$
ones in class $i$ contribute a factor $1/h_i!$ to the mass, inclusion and exclusion give
\begin{equation}\label{eq:4.6}
 \mathcal M_2(k,s,G^\circ)=\sum_{0\le h\le k}
 \frac{(-1)^{\sum_i h_i}}{\prod_i h_i!}\,\mathcal M_1(k-h,s-h,G^\circ).
\end{equation}
Indeed, a tuple with $b_i$ ones in each class receives the multiplier
$\prod_i\sum_{h_i=0}^{b_i}(-1)^{h_i}\binom{b_i}{h_i}$, which vanishes unless every $b_i$ is
zero.

Restoring the pair counts at the prescribed $k$ recovers~\eqref{eq:4.1}. For fixed $r$ there
are polynomially many shifts and candidate matrices. All shifts can use the same $B$ and
primes, so the sample orders are known in advance and~\eqref{eq:4.2} bounds all exponents
and factorial arguments by polynomials.
\end{proof}

\Needspace{6\baselineskip}
\section{Forcing the first three layers of a set}
\label{sec:5}

Since Lemma~\ref{stmt:4.2} allows only a fixed number of classes, we cannot assign one to
each subset. Instead we give a class to each possible \emph{label}, which may occur
arbitrarily often, and use extremal values of the gcd sums to force the underlying subsets.

Fix three disjoint finite alphabets $\mathcal A_1,\mathcal A_2,\mathcal A_3$. For $j=1,2,3$
we label each $j$-element subset of $[d]$ by a letter of $\mathcal A_j$. The data vector
$\eta$ records the following statistics.

\begin{enumerate}[leftmargin=2.1em,topsep=3pt,itemsep=1.5pt,parsep=0pt,label=(\arabic*)]
\item The number of occurrences of each letter.
\item For each pair of letters on consecutive layers, the number of containments of a set
with the first letter in a set with the second.
\item For every $U\subseteq\mathcal A_2$, the number $J_U$ of unordered pairs of distinct
two-sets with both letters in $U$ that intersect.

\end{enumerate}
Let $\mathcal T(d,\eta)$ count labelings of the three layers of $[d]$ that realize all these
statistics simultaneously. For fixed alphabets the number of coordinates is constant and
each is at most $d^6$, giving a box of polynomial size.

The construction will use a class consisting of all primes below a large cutoff, with every
other part coprime to six. This explains the need to remove ones in \S{}\ref{sec:4.3}.
Replacing $2,3$ by $1,4$ would preserve the class size, the sum, and every gcd sum, yet
increase the reciprocal centralizer weight by a factor of $3/2$.

\Needspace{4.2\baselineskip}
\begin{lemma}\label{stmt:5.1}
For $d\ge6$ and fixed alphabets, the entire table $\mathcal T(d,\cdot)$ is recoverable
from~$F$~under~$\le_{\mathrm{tt}}^p$.
\end{lemma}

\begin{proof}
The two primes in \S{}\ref{sec:4} distinguished classes by their exponents. Here each
element of $[d]$ gets a prime of its own. To count incidences by rounding, we want
intersections of the same size to contribute nearly equal amounts, so we choose $d$
consecutive primes $p_1<\cdots<p_d$ with
\[
 P=p_1>1000d^8,\qquad p_d\le(1+\epsilon)P,\qquad
 \epsilon=1/(1000d^8).
\]
By \S{}\ref{sec:4.1} there are $\Omega(Y/\log Y)$ primes between $\sqrt Y$ and $Y$ for large
even $Y$. Split this interval into $O(\log Y)$ intervals of endpoint ratio at most two, then
divide each into $\lceil1/\epsilon\rceil$ equal pieces. The resulting $O(d^8\log Y)$ pieces
have endpoint ratio at most $1+\epsilon$. Taking $Y$ of order $d^{16}$ with a sufficiently
large constant gives $\sqrt Y>1000d^8$ and more than $d$ primes per piece on average. We can
therefore double the search limit until we find such a piece and take its first $d$ primes.

\smallskip\noindent\textit{Rounding.} Suppose $U'$ is a sum of at most $d^6$ products of at
most $s$ selected primes, where $1\le s\le4$ and an empty product is one. If $I$ counts
products of exactly $s$ factors, then
\begin{equation}\label{eq:5.1}
 0\le\frac{U'}{P^s}-I
 \le d^6\left((1+\epsilon)^s-1+\frac{(1+\epsilon)^{s-1}}P\right)<1 .
\end{equation}
Integer division by $P^s$ therefore recovers $I$. We will use this observation first to
force the sets and then to read their incidences.

Let $\mathcal P_{<P}$ be the set of primes below $P$. For $A\subseteq[d]$ put
$p_A=\prod_{i\in A}p_i$, and let $\mathcal L_j$ consist of the $\binom dj$ products $p_A$
with $|A|=j$. Each letter gets one class in Lemma~\ref{stmt:4.2}. An extra class has the
cardinality and sum of $\mathcal P_{<P}$.

On layer $j$ the letter classes must have the combined cardinality and sum of $\mathcal
L_j$. We call an allocation of these two totals among the letters on each of the three
layers a \emph{split}. There are polynomially many splits because the number of classes is
fixed and the totals have polynomial magnitude.

For each split we compare the gcd sums within and between layers, treating $\mathcal P_{<P}$
as a further layer. We compute the target sums directly from the intended sets and the
actual sums by adding entries $G_{ij}$ in a cell of~\eqref{eq:4.1}. We retain the cell
precisely when all sums agree. This condition forces the sets themselves.

\smallskip\noindent\textit{The primes.} Within the union of the extra class and layer one,
the gcd sum has its minimum possible value $\binom{|\mathcal P_{<P}|+d}{2}$. The parts are
therefore pairwise coprime. Since every part is at least two, their least prime divisors are
distinct, so their total is at least the sum of the first $|\mathcal P_{<P}|+d$ primes. Our
choice of consecutive primes makes this bound an equality. Each part must then equal its
least prime divisor, and together they form that initial segment of primes. The extra class
has the minimum sum for its cardinality, forcing it to be $\mathcal P_{<P}$ and leaving
precisely the selected $d$ primes in layer one.

\smallskip\noindent\textit{The products.} For $j=2,3$ put $k=\binom dj$.
Applying~\eqref{eq:5.1} with $s=j+1$ puts the entire prescribed sum on layer $j$ below
$P^{j+1}$, so each of the $k$ parts has at most $j$ distinct selected prime divisors. In the
gcd sum against the singleton layer, every comparison contributes either one or a selected
prime. Applying~\eqref{eq:5.1} again, now with $s=1$, recovers the same $jk$ incidences as
for the intended products. Every part must therefore attain its maximum of $j$.

To see that no set of divisors occurs twice, observe that two distinct intended products
share at most $j-1$ primes. By~\eqref{eq:5.1} with $s=j$, their entire within-layer gcd sum
is below $P^j$, whereas two parts with the same selected support would alone contribute at
least $P^j$. Consequently every $j$-subset occurs exactly once. Each part is at least the
product of its support, so equality of the total sums forces equality term by term.

\smallskip\noindent\textit{The incidences.} A set on layer $s$ lies in a set on layer $s+1$
precisely when the two products share $s$ primes. Likewise, two distinct two-sets intersect
precisely when their products share one prime. We can now apply~\eqref{eq:5.1} to read
containment counts from the cross sums and $J_U$ from the gcd sum within the union of pair
classes labeled by $U$. Along with the class sizes, this gives all coordinates of $\eta$ in
the same cell.

Since the unscaled parts are all distinct, every multiplicity factorial in~\eqref{eq:4.1} is
one. Each labeling occurs in exactly one split and cell, and all labelings have the same
mass with reciprocal
\[
 \prod_{p\in\mathcal P_{<P}}p\ \prod_{j=1}^3\prod_{x\in\mathcal L_j}x .
\]
This integer has polynomial bit length. Grouping the cells by $\eta$ and multiplying their
combined mass by this factor gives $\mathcal T(d,\eta)$.
\end{proof}

\Needspace{6\baselineskip}
\section{Counting computations by labeling subsets}
\label{sec:6}

A zero containment count in \S{}\ref{sec:5} imposes a rule everywhere. If the count for a
pair label and a triple label is zero, no triple with that label may contain such a pair. We
will use this observation to enforce the rules of a computation on a square grid.

Beame, Van den Broeck, Gribkoff, and Suciu~\cite[Lemmas 3.8--3.9]{beame-et-al} use a related
encoding in their three-variable model-counting theorem. Here we must express every local
condition through the three statistics of \S{}\ref{sec:5} and control exactly how many
labelings represent each computation.

\Needspace{4.2\baselineskip}
\begin{theorem}[incidence counts]\label{stmt:6.1}
For every $f\in\#\mathrm P_1$ there are fixed finite alphabets, a polynomially bounded and
polynomial-time computable odd integer $m=m(\ell)\ge3$, and a polynomial-time list $E_\ell$
of distinct data vectors such that
\begin{equation}\label{eq:6.1}
 \sum_{\eta\in E_\ell} \mathcal T(2m,\eta)=(2m)!\,f(1^\ell).
\end{equation}
The alphabets may depend on the machine for $f$, and we use only the three kinds of
statistics listed in \S{}\ref{sec:5}. Consequently any sequence that allows us to recover
these tables for every fixed choice of alphabets by polynomial-time nonadaptive queries is
$\#\mathrm P_1$-hard under the same reductions.
\end{theorem}

\begin{proof}
We describe the alphabets together with the constraints on a data vector. A forbidden label
is omitted or assigned a count of zero, and a forbidden incidence between consecutive layers
requires the corresponding containment count to be zero.

\Needspace{5\baselineskip}
\subsection{Rows, columns, and arrows}
\label{sec:6.1}

We represent each row and each column by a separate point. A row and a column determine a
cell, whose label gives its tile. If a pair of rows carries an arrow, then those rows and
any one column form a triple that can compare the two tiles in that column
(Figure~\ref{fig:6.2}). Our first task is to force the arrows on each axis to form a single path.

\smallskip\noindent\textit{Directing an unordered pair.} Choose $m=2t+1$ with $t\ge1$. We
color the points of $[2m]$ with four colors $R_0,R_1,C_0,C_1$ of respective sizes
$t+1,t,t+1,t$. The row colors will alternate along the path, so we can direct an unordered
pair of consecutive rows by naming the color of its source. We do the same for columns.

For each color class of size $s$ we prescribe $\binom s2$ copies of a filler label confined
to pairs within that class. This exhausts the pairs with equal colors. Each remaining label
specifies two different colors and forbids any endpoint of another color. Hence a pair with
this label must have one endpoint of each specified color.

Between $R_0$ and $R_1$ there are three labels, one plain and one for each arrow direction.
We prescribe $t$ arrows in each direction and require the arrows of each direction
separately to form a matching. This last condition is $J_U=0$ for the set $U$ of labels for
that direction. Imposing the same rules on the columns gives four matching tests in all.
Each axis now has $m-1$ arrows, with at most one incoming and one outgoing arrow at each
point. A cycle could still occur.

\Needspace{5\baselineskip}
\subsection{How the diagonal forces the order}
\label{sec:6.2}

Each cell label records the colors $(R_a,C_b)$ of its row and column, a sign from
$\{-1,0,1\}$, and a tile. We prescribe $m$ zeros and apply a fifth matching test to the
union of all cell labels with sign zero. There is now exactly one zero in each row and
each column. Along a row arrow the sign in each fixed column may only increase or stay the
same. Along a column arrow the sign in each fixed row may only decrease or stay the same.
Section~\ref{sec:6.3} will express these comparisons by incidence counts.

On a directed cycle of rows the signs in any fixed column would have to be constant around
the cycle. Taking the column that contains the zero of one of these rows would give several
zeros in that column. By symmetry there is no cycle of columns either. Each axis is
therefore a union of directed paths, including isolated points. Each path has one fewer arrow than points, so $m$ points and $m-1$ arrows give a single path
on each axis. The row path
starts in $R_0$ and the column path in $C_0$, since these colors have one extra point each.

\Needspace{6\baselineskip}
In path order write the rows as $r_1,\ldots,r_m$ and the columns as $c_1,\ldots,c_m$. Below
a zero all signs are positive, and to its right all are negative. If two zeros came in
reverse order, the lower right corner of their rectangle would have both signs
(Figure~\ref{fig:6.1}). The zeros therefore give an increasing bijection of $[m]$ with
itself. They lie on the diagonal and force the sign $\operatorname{sgn}(i-j)$ at $(i,j)$,
which indeed satisfies every comparison.

\begin{figure}[!htbp]
\centering
\scalebox{1.12}{%
\begin{tikzpicture}[paper]
  % The forced signs, in path order.
  \begin{scope}[x=18pt,y=18pt]
    \foreach \i in {1,...,5} {
      \fill[black!11] (\i-1,5-\i) rectangle (\i,6-\i);
      \node at (\i-.5,5.53) {$c_{\i}$};
      \node at (-.59,5.5-\i) {$r_{\i}$};
    }
    \draw[black!45,line width=.32pt,step=18pt] (0,0) grid (5,5);
    \foreach \i in {1,...,4} {
      \draw[guide] (\i-.19,5.53) -- (\i+.19,5.53);
      \draw[guide] (-.59,5.19-\i) -- (-.59,4.81-\i);
    }
    \foreach \i in {1,...,5} {
      \foreach \j in {1,...,5} {
        \node at (\j-.5,5.5-\i) {$\ifnum\i=\j\relax 0\else\ifnum\i<\j\relax -\else +\fi\fi$};
      }
    }
  \end{scope}
  % Rows i < j, columns p < q. The two zeros force opposite signs at (j,q).
  \begin{scope}[shift={(151,10)},x=36pt,y=36pt]
    \fill[black!11] (1,1) rectangle (2,2) (0,0) rectangle (1,1);
    \draw[black!45,line width=.32pt,step=36pt] (0,0) grid (2,2);
    \node at (.5,2.30) {$c_p$};
    \node at (1.5,2.30) {$c_q$};
    \node at (-.33,1.5) {$r_i$};
    \node at (-.33,.5) {$r_j$};
    \draw[guide] (.76,2.30) -- (1.24,2.30);
    \draw[guide] (-.33,1.26) -- (-.33,.74);
    \node at (1.5,1.5) {$0$};
    \node at (.5,.5) {$0$};
    \node at (1.5,.5) {$?$};
    \draw[arrow] (1.5,1.27) -- (1.5,.72);
    \draw[arrow] (.70,.5) -- (1.28,.5);
    \node at (1.76,.80) {$+$};
    \node at (1.19,.25) {$-$};
  \end{scope}
\end{tikzpicture}%
}
\caption{The signs increase weakly down columns and decrease weakly along rows. On the right, zeros
at $(i,q)$ and $(j,p)$ with $i<j$ and $p<q$ would force opposite signs at $(j,q)$.}
\label{fig:6.1}
\end{figure}

\Needspace{5\baselineskip}
\subsection{Testing adjacent cells}
\label{sec:6.3}

An arrow and a point of the other axis specify two neighboring cells. We check their signs
and tiles together. For example, if $T_{ij}$ is the tile at $(r_i,c_j)$, the arrow $r_i\to
r_{i+1}$ requires $T_{i+1,j}$ to be a permitted vertical neighbor of $T_{ij}$.

\smallskip\noindent\textit{One label per comparison.} A triple is either active or has a
single filler label. An active label specifies the arrow direction (one of $R_0\to R_1$,
$R_1\to R_0$, $C_0\to C_1$, or $C_1\to C_0$), together with the sign and tile of the source
cell. We forbid all pair labels inside this triple except the following three kinds.

\begin{enumerate}[leftmargin=2.1em,topsep=3pt,itemsep=1.5pt,parsep=0pt,label=(\arabic*)]
\item The specified arrow.
\item A cell with the source color and the specified sign and tile.
\item A cell with the target color whose sign and tile pass both tests against the source.
\end{enumerate}

These restrictions use only zero containment counts. No pair of equal colors is allowed,
so the triple uses three distinct colors. Two of them must belong to the same axis, and
the only allowed pair on one axis is the specified arrow. The two remaining pairs are
cells. They share the third point, so the triple label need not record its color. The
colors on the arrow distinguish source from target (Figure~\ref{fig:6.2}).

\begin{figure}[!htbp]
\centering
\scalebox{1.15}{%
\begin{tikzpicture}[paper]
  % A directed pair on the row axis and its two cells.
  \coordinate (r) at (0,59);
  \coordinate (s) at (0,5);
  \coordinate (c) at (78,32);
  \draw[arrow,shorten <=3pt,shorten >=3pt] (r) -- (s);
  \draw[line width=.55pt] (r) -- (c) -- (s);
  \foreach \p in {r,s,c} \fill[ink] (\p) circle (1.65pt);
  \node[anchor=east] at (-5,59) {$r_2$};
  \node[anchor=east] at (-5,5) {$r_3$};
  \node[anchor=west] at (83,32) {$c_3$};
  \node at (44,57) {$(-,T_{23})$};
  \node at (44,7) {$(0,T_{33})$};
  % The same two cells in the grid.
  \begin{scope}[shift={(150,5)}]
    \fill[black!10] (0,0) rectangle (44,22);
    \draw[black!48,line width=.38pt] (0,0) rectangle (44,44) (0,22) -- (44,22);
    \node at (22,55) {$c_3$};
    \node at (-11,33) {$r_2$};
    \node at (-11,11) {$r_3$};
    \node at (22,33) {$(-,T_{23})$};
    \node at (22,11) {$(0,T_{33})$};
    \draw[arrow] (-11,26.8) -- (-11,17.2);
  \end{scope}
\end{tikzpicture}%
}
\caption{The triple $\{r_2,r_3,c_3\}$ checks one step down column three. Its label records the arrow
$R_1\to R_0$ and the source $(-,T_{23})$. The target $(0,T_{33})$ passes the sign test and
must also satisfy the vertical tile rule.}
\label{fig:6.2}
\end{figure}

Exactly $2m(m-1)$ triples consist of an arrow and a point of the other axis. Requiring this
many active triples forces every comparison. Each label is fixed by the arrow and source
cell and is allowed precisely when the target passes both tests.

\smallskip\noindent\textit{Locating the boundary.} A tile may mark any subset of its four
sides as exterior. The compatibility tests forbid either tile from marking a shared edge as
exterior. We multiply the count of each cell label by its number of marked sides and require
the sum to be $4m$. Since $4m(m-1)$ of the $4m^2$ sides belong to shared edges, all $4m$
exposed sides must be marked, including both at each corner.

\Needspace{4\baselineskip}
\subsection{One tiling per accepted witness}
\label{sec:6.4}

To see why the witness formulation in \S{}\ref{sec:1} preserves counts, recall that a
nondeterministic machine can guess a witness bit by bit and run the deterministic test.
Conversely, we encode a path by one fixed-width transition code per step up to the time
bound. Distinct choices have distinct codes even when their effects agree. The verifier
rejects invalid codes and requires zero padding after the machine halts, giving each
accepting path a unique witness.

On input $1^\ell$ the grid records the deterministic test of a witness of length $b(\ell)$.
We use a single tape with a left boundary, moves of size at most one, and absorbing halting
states. A fixed number of tracks and a bounded number of sweeps per step suffice to simulate
a multitape verifier in polynomial time. Two tracks initially contain $1^\ell$ and the
witness, followed by blanks. All other tracks start blank. For a polynomial time bound
$h(\ell)$ on this simulation, we take $m$ to be the least odd
integer at least $2+\max\{\ell,b(\ell),h(\ell)\}$. This leaves room for both prefixes and
keeps the right boundary out of reach.

Each row gives a configuration in tape letters, with the state at the head position. A tile
is a window of three symbols centered at its column. An exterior symbol is forbidden at the
center and occurs in a side slot exactly when that side is marked. Horizontal neighbors must
agree on their two overlapping symbols (Figure~\ref{fig:6.3}), so the centers determine all
the windows.

\begin{figure}[!htbp]
\centering
\scalebox{1.08}{%
\begin{tikzpicture}[paper]
  % Each pair of shaded symbols is shared by two horizontally adjacent tiles.
  \foreach \x/\j/\start in {0/2/38,173/3/0}{
    \begin{scope}[xshift=\x pt]
      \foreach \y/\i in {0/2,-55/3}{
        \begin{scope}[yshift=\y pt]
          \node[anchor=east] at (-8,11) {$T_{\i\j}$};
          \fill[black!12] (\start,0) rectangle ++(76,22);
          \draw[black!50,line width=.44pt] (0,0) rectangle (114,22)
            (38,0)--(38,22) (76,0)--(76,22);
        \end{scope}
      }
      % The whole upper window determines only the lower center.
      \draw[brace] (113,-3) -- (1,-3);
      \draw[arrow] (57,-7) -- (57,-30);
    \end{scope}
  }
  \foreach \x/\before/\after in {19/a/a,57/{(q,b)}/{b'},95/c/{(q',c)},
                                 192/{(q,b)}/{b'},230/c/{(q',c)},268/d/d}{
    \node at (\x,11) {$\before$};
    \node at (\x,-44) {$\after$};
  }
\end{tikzpicture}%
}
\caption{The head reads $b$ in state $q$, writes $b'$, and moves right in state $q'$. The
shaded pairs agree across each row. Each upper window determines the center of the tile
below it. The arrow from $T_{23}$ to $T_{33}$ illustrates the vertical tile test in
Figure~\ref{fig:6.2}.}
\label{fig:6.3}
\end{figure}

On the top row the horizontal test forbids a blank followed by a nonblank on either initial
track. The counts of top-marked cell labels with a nonblank center must sum to $\ell$ on the
input track and $b(\ell)$ on the witness track. This forces prefixes of the prescribed
lengths, all ones for the input and arbitrary bits for the witness. Other tracks are blank,
and the initial head occurs exactly at the tile marked both top and left.

Since the head moves at most one place, only a head at the center or an immediate neighbor
can affect the next central symbol. The upper window of a vertical pair therefore determines
the new letter and whether a head arrives or stays, with its new state. The lower center
must carry that symbol. Starting from the unique initial head, induction forces the
deterministic run with exactly one head on the bottom row. Forbidding a nonaccepting head
state on bottom-marked tiles thus enforces acceptance. Distinct witnesses differ on the
first row even if a bit is never read.

\Needspace{11\baselineskip}
\subsection{The multiplicity}
\label{sec:6.5}

The two paths and the top row of a valid labeling recover, respectively, a listing
\[
 (r_1,\ldots,r_m,c_1,\ldots,c_m)
\]
of $[2m]$ and an accepted witness. Conversely, any such listing fixes the alternating
colors, the arrows between successive points of each axis, and the signs of all cells. The
witness determines the run and hence every tile, including its boundary marks. Each
comparison now has its unique active label, and all other triples have the filler label.
These constructions are inverse, giving exactly $(2m)!$ labelings per accepted witness.

To form $E_\ell$ we list the vectors in the box of \S{}\ref{sec:5} that pass all the tests.
Linear combinations of label counts prescribe the populations, the number of active triples,
the boundary, and the two prefix lengths. Zero containment counts enforce the local rules,
and the five matching tests use intersection counts. Unrealized vectors contribute zero. The
box has fixed dimension and polynomial side lengths, so the list takes polynomial time to
form. This proves~\eqref{eq:6.1}.
\end{proof}

\Needspace{6\baselineskip}
\section{The nonadaptive reduction}
\label{sec:7}

\begin{proof}[Proof of Theorem~\ref{stmt:1.1}, hardness]
Given $1^\ell$, we form the list $E_\ell$ of Theorem~\ref{stmt:6.1} for the fixed alphabets
and side length $m=m(\ell)$. Proposition~\ref{stmt:3.1} recovers $F$ from $u$, and
Lemma~\ref{stmt:5.1} then recovers $\mathcal T(2m,\cdot)$ from $F$. By~\eqref{eq:6.1},
summing the entries indexed by $E_\ell$ and dividing by $(2m)!$ gives $f(1^\ell)$.

It remains to bound the graph orders and check that we can specify them all in advance. A
split in \S{}\ref{sec:5} determines the composite length $M$ in~\eqref{eq:4.2} and the total
number $K$ of parts. Both have polynomial magnitude in $\ell$, since the number of classes
depends only on the machine. Every shift in~\eqref{eq:4.6} can use this same $M$ and can
only decrease $K$.

For a nonempty target, Lemma~\ref{stmt:2.1} with cutoff $MK$ uses $C=O(M^2K^2)$ slots and
hence values of $F$ at orders at most $MC=O(M^3K^2)$. Let $N_*$ be the largest order needed
over all splits and shifts, or one if there are none. By~\eqref{eq:3.1} we can obtain every
required value from a single batch of $2N_*+1$ consecutive graph counts starting at
$256(N_*+1)^2$. For a single split the largest graph order needed is $O(M^6K^4)$.

To express this bound in terms of the input, suppose $m=O(\ell^\xi)$ with $\xi\ge1$ and
let $r$ count the classes in \S{}\ref{sec:5}, including the extra class. Let $\mathcal B$
be the tile alphabet including boundary marks. For each of the three signs and each tile
we have four cell labels, one per color pair, and four active triple labels, one per arrow
direction. Including the four pair fillers, six labels on the axes, and one triple filler
gives $10+12|\mathcal B|$ pair labels and $1+12|\mathcal B|$ triple labels. Adding the
four point labels and the extra class gives $r\le16+24|\mathcal B|$.

With $d=2m$, the chosen primes are $O(d^{16})$. The extra class therefore contains
$O(d^{16})$ primes, while the
three layers together have $O(d^3)$ parts, each a product of at most three chosen primes.
Thus $K$ and $B$ are polynomial in $d$ with absolute exponents, and~\eqref{eq:4.2} gives
$M=d^{O(r^2)}$. Taking the maximum over splits bounds the largest graph order by
$\ell^{O(\xi r^2)}$.

The input therefore fixes a polynomial-sized batch before any reply arrives. Each answer at
order $N$ has at most $\binom N2+1$ bits, and Lemma~\ref{stmt:2.1} bounds the interpolation
cost. Since the tables in \S{}\S{}\ref{sec:4}--\ref{sec:5} have polynomially many entries
and all exponents and factorial arguments have polynomial magnitude, even the product of the
denominators has polynomial bit length. The divisions in~\eqref{eq:4.5} and~\eqref{eq:6.1}
and the sum in~\eqref{eq:4.6} give a polynomial-time decoder, proving $f\le_{\mathrm{tt}}^p
u$.
\end{proof}

\clearpage
\Needspace{10\baselineskip}
\part{Membership}

\section{Division by counting carries}
\label{sec:8}

We first give a local rule for dividing a sum by the order of a group. In
\S{}\S{}\ref{sec:9}--\ref{sec:10} we apply it to all graphs to prove membership in
Theorem~\ref{stmt:1.1}. In \S{}\S{}\ref{sec:11}--\ref{sec:12} we adapt the argument to
allowed degrees and prove Theorem~\ref{stmt:1.3}.

Let $L=n!$, and recall that $F_\lambda=2^{e(\lambda)}$ graphs are fixed by a permutation of
type $\lambda$. The $L/z_\lambda$ permutations of this type contribute the integer
$W_\lambda=(L/z_\lambda)F_\lambda$ to the numerator in~\eqref{eq:2.1}. Dividing each
contribution separately gives
\begin{equation}\label{eq:8.1}
 u_n=\sum_{\lambda\vdash n}\left\lfloor\frac{W_\lambda}{L}\right\rfloor+C_n,\qquad
 C_n=\frac1L\sum_{\lambda\vdash n}(W_\lambda\bmod L).
\end{equation}
To count the integer parts we guess a partition and a position in its integer part. By a
position in an integer $a\ge0$ we mean an index $0\le j<a$. Storing the multiplicities of
the parts in length order and $j$ in binary, both with fixed widths, gives each position one
description.

Pak and Zhang~\cite[Lemma 4.2]{pak-zhang} give a general way to interpret an exact quotient as a
count if the verifier may compare two counts. Here we can test any one of the positions
above in polynomial time. To recover $C_n$ with the same time bound per witness, we need a
way to compare remainders locally.

\Needspace{4\baselineskip}
\subsection{Splitting and joining sums}
\label{sec:8.1}

At $n=3$ the three inputs $W_\lambda$ are $8,12,4$. Their remainders modulo six add to six.
We could collect that carry in one addition. Figure~\ref{fig:8.1} shows another way to
obtain the same answer, in which one contribution first splits into two.

\begin{figure}[!htbp]
\centering
\scalebox{1.12}{%
\begin{tikzpicture}[paper]
  \node[draw,circle,minimum size=24pt,line width=.6pt] (split) at (0,0) {$-1$};
  \node[draw,circle,minimum size=24pt,line width=.6pt] (join) at (119,0) {$+2$};
  \draw[edge] (-66,0) -- node[above=4pt] {$8$} (split);
  \draw[edge] (split.30) .. controls (39,23) and (80,23) .. node[above=3pt] {$5$} (join.150);
  \draw[edge] (split.330) .. controls (39,-23) and (80,-23) .. node[below=3pt] {$3$} (join.210);
  \draw[edge] (119,48) -- node[right=4pt] {$12$} (join);
  \draw[edge] (119,-48) -- node[right=4pt] {$4$} (join);
  \draw[edge] (join) -- node[above=4pt] {$24$} (185,0);
\end{tikzpicture}%
}
\caption{The labels on the arrows are integers before reduction modulo six. Splitting eight
gives $(2-5-3)/6=-1$. At the second node the incoming remainders sum to twelve and the
outgoing remainder is zero. The net carry is one.}
\label{fig:8.1}
\end{figure}

Here is the general rule. We use a finite directed graph of additions and splittings,
allowing parallel edges. To distinguish it from the graphs being counted, we call it a
network and its vertices nodes. An input edge has only a head, an output edge only a tail. A
node can split zero into several nonzero terms, in which case it needs no incoming edges.

\Needspace{5\baselineskip}
\begin{lemma}[local division]\label{stmt:8.1}
Let $L$ be a positive integer. Suppose nonnegative integers $W_i$ sum to $LR$ for an integer
$R$. Write $I(v)$ and $O(v)$ for the incoming and outgoing edges at $v$. Let the edges have
values in a commutative ring $A$ with an additive map $\rho:A\to\mathbb Z/L\mathbb Z$
sending $1$ to $1$. The input values are $W_i\cdot 1_A$, the output values are zero, and the
incoming and outgoing sums at each node agree in $A$. Write $r(e)$ for the representative in
$[0,L)$ of the projection of the value on edge $e$. Then
\begin{equation}\label{eq:8.2}
 c(v)=\frac{\sum_{e\in I(v)}r(e)-\sum_{e\in O(v)}r(e)}{L},
 \qquad R=\sum_i\lfloor W_i/L\rfloor+\sum_v c(v).
\end{equation}
Each $c(v)$ is an integer with absolute value at most the number of edges incident to $v$.
\end{lemma}

\begin{proof}
Additivity makes the numerator defining $c(v)$ divisible by $L$, and every remainder is
smaller than $L$. When we sum over the nodes, each internal remainder appears once with each
sign. Only the input remainders remain, giving~\eqref{eq:8.2}.
\end{proof}

We will often apply the same additive map to every edge of a portion of the network. For
example, we can keep a polynomial identity during a calculation and take one coefficient of
each complete edge value at the end. Additivity preserves the identity even when taking a
coefficient would fail to preserve a product.

\Needspace{4\baselineskip}
\subsection{From signs to witnesses}
\label{sec:8.2}

A \emph{signed copy} is a node $v$ together with an index $0\le j<|c(v)|$. It has the sign
of $c(v)$. Once we can reconstruct all incident edge values from the node, we can validate
the index and determine the sign. The verifier will never have to follow a path through the
network.

\Needspace{5\baselineskip}
\begin{lemma}[counting witnesses]\label{stmt:8.2}
Suppose the floor positions in~\eqref{eq:8.2} have unique polynomial-length descriptions
checkable in polynomial time. Suppose also that the signed copies have unique $b$-bit codes
with polynomial-time validation and sign computation. If all $b$-bit words can be injected
into the floor positions with polynomial-time image recognition and inversion, then $R$
counts polynomial-time verifiable witnesses. All lengths and algorithms are uniform in the
input.
\end{lemma}

\begin{proof}
Guess a floor position and reject if it is invalid. If it lies in the image, recover its
word. Put $\epsilon$ equal to the sign if this word encodes a signed copy, and zero in all
other cases, including positions outside the image. With one final bit give the position
$1+\epsilon$ accepting continuations. Every floor position thus contributes one before
correction, and every signed copy changes the count once. Equation~\eqref{eq:8.2} gives $R$.
We require zeros in all unused fields and pad the descriptions to a common polynomial
length.
\end{proof}

Pak and Slonim~\cite[equation (3.3) and \S{}7.1]{pak-slonim} obtain the same
multiplicity $1+\epsilon$. At each entry of a rational matrix they subtract the carry in
its column from the carry in its row. In our network a node may contribute several units
of either sign, so we assign each unit its own position. As Pak~\cite[\S{}6.5]{pak-xyz}
points out, having enough positions alone does not explain how to remove witnesses.
The image test in Lemma~\ref{stmt:8.2} tells us exactly which positions to adjust.

We use one convention throughout. If a sum is indexed by words, a node for a prefix
represents the sum over its completions. Extending one symbol at a time splits the sum, and
reversing the arrows joins it. For such a tree we must give a polynomial-time procedure for
computing each prefix sum and listing the children. Even a sum that vanishes may have
nonzero terms, so we retain its branches.

For~\eqref{eq:8.1} we aim to encode each signed copy in $b=O(n\log n)$ bits. A full witness
also specifies a floor position, whose index can take $\Theta(n^2)$ bits. The first $2^b$
positions at the identity then give the required injection for all sufficiently large $n$,
since
\[
 \log_2(2^{\binom n2}/n!)=\tfrac12 n^2-O(n\log n).
\]
What remains is to transform the $W_\lambda$ to zero outputs by identities with short
descriptions. Our destination is a sum over colorings, where divisibility by $n!$ can be
seen separately for each orbit.

\Needspace{6\baselineskip}
\section{A determinant for fixed graphs}
\label{sec:9}

In \S{}\ref{sec:2} we counted edge orbits by looking at two cycles at a time. To pass from
graphs to colorings we need to separate those cycles. We will build a determinant by adding
one cycle at a time, then average its rows to obtain a sum of products with one factor per
cycle.

\Needspace{5\baselineskip}
\subsection{What a new cycle contributes}
\label{sec:9.1}

For the standard permutation of type $\lambda$ on $[n]$, write the cycles on consecutive
intervals in order of length, each in increasing order. In a fixed graph $G$ every vertex of
a cycle $C$ has the same degree $d_C(G)$. We mark this degree by $x_C$ and count edge ends
with $z$. Put
\[
 N=\binom n2,\qquad D=2N,\qquad X_C=x_C z^{|C|}.
\]
Since $\sum_C |C|d_C(G)=2|E(G)|$, the weight of $G$ is $\prod_C X_C^{d_C(G)}$. For an orbit
$O$ of unordered pairs of distinct vertices, write $a_O$ for the weight of the graph with
edge set $O$. Each orbit can be chosen independently, so the enumerator of fixed graphs is
\[
 P_\lambda(z,x)=\sum_{G\ \mathrm{fixed}}z^{2|E(G)|}\prod_C x_C^{d_C(G)}
 =\prod_O(1+a_O).
\]

For example, add a four-cycle of weight $X$ to a two-cycle of weight $Y$. The sides of the
square form one orbit of degree two at every corner, and the diagonals form one of degree
one. Between the cycles there are two orbits, each meeting every corner once and each of the
two old vertices twice. The new factors are therefore
\[
 \underbrace{(1+X^2)(1+X)}_{\text{within the square}}\,
 \underbrace{(1+XY^2)^2}_{\text{between the cycles}}.
\]

A determinant will give us factors $1-a_O$. To obtain the plus signs, we use
$1-a_O^2=(1-a_O)(1+a_O)$ and perform the same calculation with the cycle weights squared.

\Needspace{5\baselineskip}
\subsection{Inserting a cycle}
\label{sec:9.2}

We represent a cycle of length $r$ and weight $X$ by $1-Xu^r$. In the coefficient array,
multiplication by this factor subtracts $X$ times row $i-r$ from row $i$. For $i<r$ this
calls for rows with negative indices. By choosing symmetric columns we can reflect these
indices back, and the reflection will account for the edges within the new cycle.

For symmetric Laurent polynomials $f_j(u)=f_j(u^{-1})$ over a commutative ring, write
\[
 \mathcal D_f(B)=\det_{0\le i,j\le n}\big([u^i]B(u)f_j(u)\big).
\]
We keep the columns $f_0,\ldots,f_n$ fixed throughout the insertions. Let $J$ reverse the
$r+1$ coordinates indexed by $0,\ldots,r$, and let $U$ shift $r$ coordinates cyclically,
multiplying by $X$ on the return,
\[
 U(v_1,\ldots,v_r)^{\mathsf T}=(v_2,\ldots,v_r,Xv_1)^{\mathsf T}.
\]

\Needspace{6\baselineskip}
\begin{lemma}[cycle insertion]\label{stmt:9.1}
If $1\le r\le n$ and $B(u)=\sum_k b_k u^k$ is a polynomial of degree at most $n-r$ with
$b_0=1$, then
\begin{equation}\label{eq:9.1}
 \mathcal D_f((1-Xu^r)B)=\mathcal D_f(B)\det(I-XJ)\det B(U).
\end{equation}
\end{lemma}

\begin{proof}
Write $R_i=([u^i]Bf_j)_j$ for all integer $i$. The new rows are $R'_i=R_i-XR_{i-r}$. The
$R_i$ themselves need not be symmetric, but multiplying by $B(u^{-1})$ restores symmetry.
Indeed,
\[
 S_i=\sum_k b_k R_{i+k}
    =\big([u^i]B(u^{-1})B(u)f_j(u)\big)_j=S_{-i}.
\]
In the new determinant, simultaneously replace the first $r+1$ rows by
\[
 \sum_k b_k R'_{i+k}=S_i-XS_{r-i},\qquad 0\le i\le r.
\]
This change is unit upper triangular since $b_0=1$ and $r+\deg B\le n$. Factoring out $I-XJ$
leaves the rows
\[
 S_0,\ldots,S_r,\ R'_{r+1},\ldots,R'_n.
\]

To compare with the old determinant, first replace its last $n-r$ rows by the same
$R'_{r+1},\ldots,R'_n$. This change is unit lower triangular. Modulo the span of these last
rows we have $R_{i+r}\equiv XR_i$ for $1\le i\le n-r$. Thus for $0\le k\le\deg B$, advancing
the list $R_1,\ldots,R_r$ by $k$ places acts by $U^k$, since each wrap around the list
contributes a factor $X$. Summing with weights $b_k$ gives
\[
 (S_1,\ldots,S_r)^{\mathsf T}\equiv B(U)(R_1,\ldots,R_r)^{\mathsf T}.
\]
Reducing $S_0$ modulo the same $n-r$ rows gives $R_0$ plus a linear combination of
$R_1,\ldots,R_r$. The remaining change of rows is therefore block triangular with
determinant $\det B(U)$.
\end{proof}

\smallskip\noindent\textit{Reading the factors.} For the edges within the new cycle, $J$
pairs distance $i$ with distance $r-i$. Each pair with $0<i<r/2$ gives $1-X^2$, and the
fixed index $r/2$ for even $r$ gives $1-X$ for the antipodal matching. Pairing $0$ with $r$
gives one extra factor $1-X^2$.

For the edges to an earlier cycle of length $s$ and weight $Y$, put $g=\gcd(r,s)$. Its
factor in $\det B(U)$ is
\[
 \det(I-YU^s)=(1-Y^{r/g}X^{s/g})^g.
\]
Indeed, stepping by $s$ around the new cycle gives $g$ circuits of length $r/g$, each making
$s/g$ full turns. On each circuit the determinant takes either the diagonal or the whole
circuit, giving $1-Y^{r/g}X^{s/g}$. These factors correspond to the $g$ cross orbits of
\S{}\ref{sec:2}, each of degree $s/g$ on the new cycle and $r/g$ on the old one.

For the square in \S{}\ref{sec:9.1} the two determinants are $(1-X^2)^2(1-X)$ and
$(1-XY^2)^2$. Apart from the extra $1-X^2$, we recover the orbit factors with minus signs.

Starting with $B=1$ and inserting all cycles, first with their given weights and then with
squared weights, we get for $j=1,2$
\begin{equation}\label{eq:9.2}
 \begin{aligned}
 B_j(u)&=\prod_C(1-X_C^j u^{|C|}),\\
 \mathcal D_f(B_j)&=\mathcal D_f(1)\prod_C(1-X_C^{2j})\prod_O(1-a_O^j).
 \end{aligned}
\end{equation}

\Needspace{5\baselineskip}
\subsection{Choosing the columns}
\label{sec:9.3}

The two products in~\eqref{eq:9.2} give
\[
 \mathcal D_f(B_2)=\mathcal D_f(B_1)\prod_C(1+X_C^2)\,P_\lambda(z,x).
\]
We are free to choose symmetric columns that make $\mathcal D_f(B_1)=1$.

Work modulo $z^{D+1}$, which retains every graph weight. The reciprocals below are finite
series in $z$ with Laurent polynomial coefficients in $u$. Put
\[
 c_0(u)=1,\qquad c_j(u)=u^j+u^{-j}\quad(j>0),\qquad
 T(\Psi)_{ij}=[u^i]\big(\Psi(u)c_j(u)\big)\quad(0\le i,j\le n).
\]

\Needspace{6\baselineskip}
\begin{proposition}\label{stmt:9.2}
The fixed graph enumerator satisfies
\begin{equation}\label{eq:9.3}
 P_\lambda(z,x)=\frac{\det T(\Psi)}{\prod_C(1+X_C^2)},\qquad
 \Psi(u)=\frac{B_2(u)}{B_1(u)B_1(u^{-1})}.
\end{equation}
\end{proposition}

\begin{proof}
For both products in~\eqref{eq:9.2} use the same columns
\[
 f_j(u)=\frac{c_j(u)}{B_1(u)B_1(u^{-1})},
\]
with $B_1$ formed from the full list of cycles. The reflected factor makes $f_j$ symmetric.
In $B_1(u)f_j(u)=c_j(u)/B_1(u^{-1})$ the highest power of $u$ is $u^j$ with coefficient one,
so the matrix for $B_1$ is unit upper triangular. The matrix for $B_2$ is $T(\Psi)$,
giving~\eqref{eq:9.3}.
\end{proof}

\smallskip\noindent\textit{Related determinants.} At the identity we recover the ordinary
degree enumerator $\prod_{v<w}(1+z^2x_vx_w)$~\cite[equation (1)]{mishna}. Bedratyuk and
Bedratyuk~\cite[Theorem 3(i)]{bedratyuk} give a determinant for the action on pairs. Taking all
cycles of length one and $f_j=c_j$ in~\eqref{eq:9.2} gives $\mathcal D_c(\prod_i(1-X_i
u))=\prod_{p\le q}(1-X_pX_q)$. The factors with $p<q$ occur in Uray's determinant for
pairwise products of roots~\cite[preprint, Definitions 3.1 and 3.3 and Lemma~3.5]{uray}.
Related determinants occur in polynomial stability~\cite[\S{}2.4.5]{cruces} and in the work
of Fu and Lascoux~\cite[Theorem 2.5]{fu-lascoux}. For the corresponding infinite Toeplitz plus
Hankel matrices, see Basor and Ehrhardt~\cite[Proposition~3.1(IV)]{basor-ehrhardt}.

\Needspace{9\baselineskip}
\smallskip\noindent\textit{Splitting the rows.} We now express each row as an average of
evaluations. Evaluating at $y$ puts the same factor $\Psi(y)$ in every entry of the row. This
factor is a product over cycles. Multilinearity will let us choose these points
independently.

Take a prime $h$ strictly between $D+2n$ and twice that number, using Bertrand's postulate
and trial division. For $n\ge2$ put
\[
 A=(\mathbb Z/L\mathbb Z)[X]/(1+X+\cdots+X^{h-1}),\qquad
 \omega=[X],\qquad \mu=\{1,\omega,\ldots,\omega^{h-1}\}.
\]
Since $h>n$, it is invertible modulo $L=n!$. We write $\mathbb E$ for the sum over $\mu$
multiplied by $h^{-1}$. For $0<|e|<h$, multiplication by $e$ permutes the exponents modulo
$h$, so $\mathbb E_{y\in\mu}y^e=0$. At $e=0$ the mean is one. The constant coordinate in the
basis $1,\omega,\ldots,\omega^{h-2}$ of $A$ gives the additive projection of
Lemma~\ref{stmt:8.1}.

In each factor of $\Psi$ the absolute exponent of $u$ in a term is at most its degree in $z$,
and products preserve this bound. Thus all exponents of $u$ in $u^{-i}\Psi(u)c_j(u)$ have
absolute value at most $D+2n<h$. Averaging selects exactly the constant term, giving
\begin{equation}\label{eq:9.4}
 T(\Psi)_{ij}=\mathbb E_{y_i\in\mu}\big[y_i^{-i}\Psi(y_i)c_j(y_i)\big].
\end{equation}

For a prefix of $q$ choices $y_0,\ldots,y_{q-1}$, use the summands inside the mean
in~\eqref{eq:9.4} for the first $q$ rows and leave the others at their means. We assign the
prefix the determinant of this matrix times $h^{-q}/\prod_C(1+X_C^2)$. The empty prefix has
value $P_\lambda(z,x)$ by~\eqref{eq:9.3}. By linearity in the next row, each prefix value is
the sum of the values of its $h$ children. This gives the split required in \S{}\ref{sec:8},
including at tuples whose determinant vanishes.

\Needspace{7\baselineskip}
\section{From fixed graphs to fixed colorings}
\label{sec:10}

A permutation fixes a coloring precisely when every cycle is monochromatic. A cycle of
length $r$ whose vertices have a color of weight $w$ then contributes $w^r$. To reach a sum
over fixed colorings, we need one list of colors that works for every cycle length. The row
evaluations in~\eqref{eq:9.4} supply such a list.

\Needspace{5\baselineskip}
\subsection{Separating the cycles}
\label{sec:10.1}

At a full tuple $y=(y_0,\ldots,y_n)$, pull $\Psi(y_i)$ out of row $i$. The remaining factor is
the same for every permutation and every choice of degree markers. Including the
normalization, it is
\[
 G(y)=h^{-(n+1)}\det_{0\le i,j\le n}\big(y_i^{-i}c_j(y_i)\big).
\]
For a cycle of length $r$ and marker $x$, put $v=xz^r$. The factor outside the determinant
in~\eqref{eq:9.3} contributes $1/(1+v^2)$ for this cycle. Its contribution to $\Psi(y_i)$ is
\[
 \frac{1-v^2 y_i^r}{(1-vy_i^r)(1-vy_i^{-r})}.
\]
Writing $y^r=(y_0^r,\ldots,y_n^r)$, we obtain
\begin{equation}\label{eq:10.1}
 \begin{aligned}
 \mathcal A(v;Y)&=\frac{1}{1+v^2}
    \prod_{i=0}^n\frac{1-v^2Y_i}{(1-vY_i)(1-vY_i^{-1})},\\
 A_r(x)&=\mathcal A(xz^r;y^r),\\
 P_\lambda(z,x)&=\sum_{y\in\mu^{n+1}}G(y)\prod_C A_{|C|}(x_C).
 \end{aligned}
\end{equation}

\Needspace{13\baselineskip}
\smallskip\noindent\textit{From coefficients to colors.} Expand $\mathcal A(v;Y)$ through
degree $D$ in $v$ before substituting the grid values. A monomial $v^sY^\alpha$ becomes
$x^s(z^s y^\alpha)^r$. Thus the degree $s$ and the weight $z^s y^\alpha$ of a color are
independent of $r$. Since $L=0$ in $A$, we can replace each integer coefficient by its
residue in $[0,L)$ and introduce that many distinct colors of this degree and weight.

For example, the coefficient of $v^2Y_0$ is $-1$. The numerator contributes this term
directly, and a product of two terms linear in $v$ cannot have exponent vector
$(1,0,\ldots,0)$ in $Y$. At $n=3$ we have $L=6$, so we introduce five colors of weight
$w=z^2y_0$. On a two-cycle they contribute $5w^2=-w^2$ in our ring. The multiplicity enters
once because the cycle makes a single choice of color.

For Theorem~\ref{stmt:1.1} we use all colors. To prepare for the degree restrictions in
\S{}\ref{sec:11}, we take $S\subseteq\{0,\ldots,D\}$ and keep the colors of degrees in
$S$. With $f_S(x)=\sum_{s\in S}x^{-s}$ their power sums are
\begin{equation}\label{eq:10.2}
 \begin{aligned}
 H_r&=\sum_{\gamma:\,s(\gamma)\in S}w(\gamma)^r
     =\sum_{s\in S}z^{rs}[v^s]\mathcal A(v;y^r)\\
    &=\mathbb E_{x\in\mu}\big[f_S(x)A_r(x)\big].
 \end{aligned}
\end{equation}
The mean tests equality of exponents since $h>D$. We compute the middle expression by
univariate series arithmetic after substituting $y^r$ for $Y$, so the verifier never
constructs the list of colors. With all degrees allowed we have $H_r=A_r(1)$.

\Needspace{4\baselineskip}
\subsection{Summing over cycle types}
\label{sec:10.2}

\Needspace{5\baselineskip}
\begin{lemma}\label{stmt:10.1}
For each tuple $y$ and each set $S$ as above, the following sum vanishes in $A[z]/(z^{D+1})$.
\begin{equation}\label{eq:10.3}
 \sum_{\lambda\vdash n}\frac{L}{z_\lambda}\prod_{r=1}^n H_r^{m_r}=0,
 \qquad m_r=b_r(\lambda).
\end{equation}
The sum over all extensions of any prefix $m_1,\ldots,m_j$ can be computed in polynomial time.
\end{lemma}

\begin{proof}
A coloring fixed by a permutation is constant on each cycle. With the weight of a coloring
defined as the product of its vertex weights, the summand counts the fixed colorings with
weights for all permutations of type $\lambda$. In the sum over permutations each orbit of
colorings contributes its common weight times the orbit size times the stabilizer order. The
last two factors multiply to $L$, which vanishes in $A$.

A prefix leaves $t=n-\sum_{r\le j}rm_r$ vertices. Its sum is zero if $t<0$. Otherwise it is
\[
 \frac{L}{t!\prod_{r\le j}r^{m_r}m_r!}
 \left(\prod_{r\le j}H_r^{m_r}\right) U_j(t),
 \qquad U_j(0)=1 .
\]
The integer quotient chooses the prescribed cycles. Among the remaining vertices the cycle
containing the least label has some length $r>j$, with $(t-1)!/(t-r)!$ ways to list its
other entries. Hence for $t>0$ we have
\[
 U_j(t)=\sum_{j<r\le t}\frac{(t-1)!}{(t-r)!} H_r U_j(t-r).
\]
We compute the table in increasing order of $t$ in polynomial time, forming both factorial
quotients in the integers before reduction.
\end{proof}

\Needspace{18\baselineskip}
\subsection{The unrestricted verifier}
\label{sec:10.3}

\begin{proof}[Proof of Theorem~\ref{stmt:1.1}, membership]
Summing the coefficients of $P_\lambda(z,1)$ through degree $D$ gives $F_\lambda$. We use
this same additive operation on the complete value of every edge in~\eqref{eq:10.1}
and~\eqref{eq:10.3}, multiplying throughout by the appropriate type multiplicity
$L/z_\lambda$. The resulting network starts with the inputs $W_\lambda$ of \S{}\ref{sec:8}.

For each type, splitting over the row evaluations in~\eqref{eq:9.4} gives one row of
Figure~\ref{fig:10.1}. With all colors allowed, $H_r=A_r(1)$, so each column contains the
terms of~\eqref{eq:10.3} multiplied by $G(y)$ before we sum coefficients. Joining types in
reverse prefix order gives zero. The two parts meet at edges indexed by a full type and
tuple, so we can evaluate a node's incident edges in either part without summing over the
other.

\begin{figure}[H]
\centering
\scalebox{1.12}{%
\begin{tikzpicture}[paper]
  \fill[black!7] (0,-8) rectangle (132,8);
  \fill[black!7] (44,-24) rectangle (88,24);
  \fill[black!15] (44,-8) rectangle (88,8);
  \draw[muted,line width=.4pt] (0,-24) rectangle (132,24)
      (0,8)--(132,8) (0,-8)--(132,-8) (44,-24)--(44,24) (88,-24)--(88,24);
  \foreach \ys/\xx in {y'/22,y/66,y''/110}{
    \node at (\xx,33) {$\ys$};
    \draw[guide] (\xx,-27)--(\xx,-37);
    \node at (\xx,-44) {$0$};
  }
  \foreach \ls/\yy in {\lambda'/16,\lambda/0,\lambda''/-16}{
    \node[anchor=east] at (-21,\yy) {$W_{\ls}$};
    \draw[arrow] (-17,\yy)--(-3,\yy);
    \foreach \ys/\xx in {y'/22,y/66,y''/110}
      \node at (\xx,\yy) {$E_{\ls,\ys}$};
  }
  \node[reading] at (237,24) {At the intersection};
  \node at (237,-1) {$\displaystyle
    E_{\lambda,y}=\sum_{j=0}^{D}[z^j]\!\left(
      \frac{L}{z_\lambda}G(y)\prod_{r=1}^{n}H_r^{m_r}\right)$};
  \node at (237,-25) {$m_r=b_r(\lambda)$};
\end{tikzpicture}%
}
\caption{Each cell is one edge. In the full array the shaded row sums to $W_\lambda$
by~\eqref{eq:10.1} and the shaded column to zero by~\eqref{eq:10.3}.}
\label{fig:10.1}
\end{figure}

To specify a node we record its stage, a type and an evaluation tuple, truncating whichever
list is still being chosen. Prefix lengths determine which entries are present. Each entry in these lists takes $O(\log
n)$ bits since $h$ is polynomial in $n$. Each node has at most $O(h+n)$ incident edges, so
the copy index also takes $O(\log n)$ bits. We use fixed widths and zero padding as in
Lemma~\ref{stmt:8.2}, checking that all specified choices are in range. A prefix of
multiplicities leaving $t$ vertices after length $j$ admits a completion exactly when $t=0$
or $t>j$.

All calculations take polynomial time. The basis of $A$ has $h-1$ entries with coefficients
modulo $L$, and the series in $z$ have at most $D+1$ entries. We can compute determinants
over these rings without division~\cite{berkowitz}. To form the mean rows in~\eqref{eq:9.4} we expand $\Psi$ through degree $D$ in $z$. The powers
of $u$ range from $-D$ to $D$, so the coefficient array has polynomial size. All series we invert have
constant term one. The constant coordinate in $A$ now gives each remainder,
and~\eqref{eq:8.2} gives the sign and number of copies.

A signed copy therefore takes $O(n\log n)$ bits. By \S{}\ref{sec:8.2} the identity supplies
enough floor positions for Lemma~\ref{stmt:8.2} to apply for all sufficiently large $n$. For
the finitely many smaller orders we can compare each adjacency matrix with all its
relabelings and accept the lexicographically least matrix in each class. This completes the
proof.
\end{proof}

In Part I the identity permutation set the scale against which we could read smaller
contributions. Here its integer part pays for every signed correction. The latter use
depends on being able to find the positions, as well as on how many there are. When the
input prescribes the allowed degrees, this distinction will matter.

\clearpage
\section{Counting graphs with a given set of allowed degrees}
\label{sec:11}

We turn to Theorem~\ref{stmt:1.3}. At the identity, specifying each graph separately would
make its degrees easy to check, but each graph would contribute only $1/n!$ to the count.
There would be no integer parts to absorb the carries. We will group graphs by a pattern
that leaves some degrees undetermined, yet lets us count exactly how many graphs pass the
tests. The number of patterns controls the length of a signed copy.

\Needspace{4\baselineskip}
\subsection{Counting edges at one end and missing edges at the other}
\label{sec:11.1}

The cases $n\le1$ and $S=\varnothing$ are immediate. For nonempty $S$ put
\[
 k=\max_{d\in S}\min(d,n-1-d).
\]
Thus $k$ measures how far the allowed degrees reach toward the middle. Complementation
replaces every allowed degree $d$ by $n-1-d$ and leaves $k$ unchanged, so we may suppose
$k\in S$. Call degrees at most $(n-1)/2$ low and all others high. Write $S_+$ and $S_-$ for
the corresponding parts of $S$.

For the moment we assign each vertex to the low or high side independently of the graph.
Write $\varepsilon_v=+1$ for low and $-1$ for high. For each pair of distinct vertices, mark
a low endpoint if the edge is present and a high endpoint if it is absent. Thus we charge a
low vertex for each neighbor and a high vertex for each nonneighbor. Counting the marks
gives the total cost
\begin{equation}\label{eq:11.1}
 \kappa_\varepsilon(G)=
 \sum_{v\ \mathrm{low}}\deg_G(v)
 +\sum_{v\ \mathrm{high}}(n-1-\deg_G(v)).
\end{equation}
Each pair contributes as follows.

\begin{center}\begin{tabular}{@{}l@{\hspace{2em}}c@{\hspace{2em}}c@{}}\toprule
Endpoints & Edge present & Edge absent\\\midrule
Both low & $2$ & $0$\\[1pt]
One low, one high & $1$ & $1$\\[1pt]
Both high & $0$ & $2$\\[1pt]
\bottomrule\end{tabular}\end{center}

In a mixed pair exactly one end is marked, whether or not the edge is present. Each
admissible graph has exactly one assignment for which every degree lies in the indicated
part of $S$. On this assignment each vertex has at most $k$ marks, so
$\kappa_\varepsilon(G)\le nk$.

Consider the star on six vertices with $S=\{1,5\}$. Here $k=1$ and the center is high, so
the five mixed pairs cost five in total. Adding an edge between two leaves raises the cost
to seven, beyond the bound of six. If instead we delete a spoke from the star, the cost
stays at five although the graph fails the degree test. The bound lets us discard some
graphs early, provided we still test the degrees of the graphs we keep.

\smallskip\noindent\textit{Bounded $k$.} We can use the marks to reduce canonization to a
single graph of bounded degree. With $l$ low and $m$ high vertices the mixed pairs give
$lm\le nk$, so the smaller side has at most $2k$ vertices. In a tie we call the high side
smaller.

Color each vertex by its side. Within a side, join two vertices if both ends of their pair
are marked. Across sides, join them if the end on the smaller side is marked. Every vertex
on the smaller side now has degree at most $k$. On the larger side a vertex has at most $k$
neighbors of its own color and at most $2k$ of the other color.

The colors tell us which pairs to complement when decoding. The star above, for example,
becomes an edgeless graph with one high vertex. All five mixed pairs had unmarked high ends,
so decoding restores the five spokes. The rule commutes with relabeling, hence a canonical
form of the colored graph gives one for the original graph.

We encode the colors by attaching two private leaves to each low vertex and three to each
high vertex. The maximum degree is at most $3k+3$, so for bounded $k$ we can canonize in
polynomial time~\cite[Theorem 4.2]{babai-luks}. The original vertices are precisely the
nonleaves. Decoding in their canonical order gives one adjacency matrix per class, and the
verifier accepts exactly the admissible matrices equal to their decoded forms.

In the rest of the proof we take $k$ sufficiently large. All estimates hold uniformly in $n$
and $S$ as $k$ grows. Thus a single absolute bound on $k$ will suffice for the canonization
argument.

\Needspace{4\baselineskip}
\subsection{Summing degree tests within a pattern}
\label{sec:11.2}

For a cycle type $\lambda$ use the standard permutation of \S{}\ref{sec:9.1}. Each graph
fixed by this permutation has constant degree $d_C$ on each cycle $C$, so it suffices to
choose one sign $\varepsilon_C$ per cycle. For this assignment we retain all fixed graphs of
cost at most $nk$. We keep even those that fail the degree tests, since their terms will be
needed when we expand the tests into sums.

Put $p=k/(n-1)$ and choose a block size
\[
 a=\max\{2,\lfloor p^{-1/3}\rfloor\}.
\]
We will see in \S{}\ref{sec:11.4} why it pays to use larger blocks when $p$ is small.

\smallskip\noindent\textit{The strips.} Order the fixed points of the permutation with the
low ones first, using label order within each side. Divide each side separately into blocks
of $a$ vertices and a possible shorter final block. Each full block forms the rows of a
rectangular strip of the adjacency matrix. Its columns are all fixed points later than that
block in the order. Thus every full low block has a column for every high vertex still in
the list. Each unordered pair occurs in at most one strip (see Figure~\ref{fig:12.1} for the
identity). Outside the strips we use one bit
per edge orbit.

In each strip we record only the marks on its row vertices. These correspond to edges in
low rows and missing edges in high rows. For a column with no recorded marks we write
$\varnothing$, and for a single mark we write a star, leaving its row unspecified. With at
least two marks we record the first two marked rows as one symbol $(i,j)$, where $i<j$,
followed by the bits for rows $j+1,\ldots,a$ in order. The columns and outside bits form a
\emph{pattern}. This determines the cost, since in particular a mixed column costs its
height regardless of which rows are marked.

\smallskip\noindent\textit{Which degrees can vary?} A singleton column contributes one edge
to its column vertex in a low strip and $a-1$ edges in a high strip, whichever row receives
the mark. Thus a vertex receives a fixed contribution from every earlier strip in which it
appears as a column. Only the row degrees can vary.

In a strip with $l$ singleton columns, write $u_i$ for the number assigned to row $i$. Its
vertex has degree $c_i+\varepsilon_i u_i$, where $c_i$ is the degree it would have if none
of the $l$ marks went to it. In Figure~\ref{fig:11.1} the second column contributes
$(1,1,0)$ to the row sums. Adding the displayed counts $(2,1,1)$ gives $(3,2,1)$.

Before we read the trailing bit, $(1,2)$ allows both $110$ and $111$. In general, $(i,j)$
fixes the bits through row $j$ and leaves the rest free, so we can sum over completions by
multiplication.

\begin{figure}[!htbp]
\centering
\scalebox{1.11}{%
\begin{tikzpicture}[paper]
  \node[reading] at (81,43) {Marks in a low strip};
  \node[reading] at (216,43) {One choice of counts};
  \foreach \xx in {10,72,98,124}{
    \fill[black!10] ({\xx-9},-10) rectangle ({\xx+9},32);
    \node at (\xx,-48) {$\star$};
  }
  % These three singleton columns have their marks in distinct rows.
  \foreach \xx in {10,72,124}
    \draw[slate,line width=.63pt] ({\xx-9},-10) rectangle ({\xx+9},32);
  \draw[slate,line width=.55pt] (-1,34)--(-7,34)--(-7,-12)--(-1,-12)
     (157,34)--(163,34)--(163,-12)--(157,-12);
  \foreach \xx/\p/\q/\r in
    {10/1/0/0,41/1/1/0,72/0/1/0,98/1/0/0,124/0/0/1,150/0/0/0}{
    \node at (\xx,25) {$\p$};
    \node at (\xx,11) {$\q$};
    \node at (\xx,-3) {$\r$};
    \node at (\xx,-21) {$\p\q\r$};
    \draw[guide] (\xx,-28)--(\xx,-39);
  }
  \foreach \i/\yy/\nmarks in {1/25/2,2/11/1,3/-3/1}
    \node at (216,\yy) {$u_{\i}=\nmarks$};
  \node[reading,anchor=east] at (-5,-21) {Mask};
  \node[reading,anchor=east] at (-5,-48) {Pattern};
  \node at (41,-48) {$(1,2)\,0$};
  \node at (150,-48) {$\varnothing$};
  \draw[muted,line width=.42pt] (269,41)--(269,-49);
  \node[reading] at (327,32) {All assignments};
  \node at (327,16) {$3^4=81$};
  \node[reading] at (327,-8) {With these counts};
  \node at (327,-30) {$\displaystyle\frac{4!}{2!\,1!\,1!}=12$};
\end{tikzpicture}%
}
\caption{The mask $110$ gives the pair $(1,2)$ followed by the bit $0$. Each shaded column
becomes a star. All 81 assignments of the stars have the same column sums, and the 12 with
the indicated counts also have the same row sums. The three outlined columns form a
permutation matrix.}
\label{fig:11.1}
\end{figure}

\Needspace{9\baselineskip}
\smallskip\noindent\textit{Summing within a pattern.} Fix the type and signs. For a pattern
$P$ and functions $g_C$ of the cycle degrees with values in a common commutative ring, put
\[
 V_P(g)=\sum_{G\in P}\prod_C g_C(d_C(G)),
\]
where the sum runs over all realizations. We can evaluate this sum one strip at a time
because the choices in each strip affect only its own rows.

Write $g_i$ for the function on the one-vertex cycle of row $i$. Let $D_i(r)$ be the total
weight from the first $i$ rows when a given set of $r$ singleton columns is assigned among
them. Only the size of the set matters. Choosing the $j$ columns assigned to row $i$ gives
\[
 D_0(r)=\mathbf1_{r=0},\qquad
 D_i(r)=\sum_{j=0}^r\binom rj g_i(c_i+\varepsilon_i j)D_{i-1}(r-j).
\]
We compute these values for $0\le r\le l$ in $O(a(l+1)^2)$ ring operations. Multiplying
$D_a(l)$ over the strips and including the fixed factors for all other cycles gives
$V_P(g)$.

To rank realizations satisfying the degree tests, we take the $g_i$ to be degree indicators.
After each singleton assignment we update the base degrees $c_i$ and apply the recurrence to
the remaining columns to count completions. Trying the rows in order gives a lexicographic
rank and its inverse in polynomial time.

Put $E_C=S_{\varepsilon_C}$. For each pattern of cost at most $nk$ the input to
Lemma~\ref{stmt:8.1} is
\begin{equation}\label{eq:11.2}
 W_P=\frac{L}{z_\lambda}V_P\big((\mathbf1_{E_C})_C\big).
\end{equation}
Each admissible fixed graph passes for exactly one assignment of sides and meets the cost
bound, so the inputs sum to $L R(n,S)$ by Burnside's lemma. For these indicators the
recurrence counts at most $a^l$ assignments in a strip. The full pattern has at most $2^N$
realizations, so we can compute $W_P$ and check a floor position in polynomial bit time.

\Needspace{5\baselineskip}
\subsection{Carrying the cost through the determinant}
\label{sec:11.3}

The determinant in~\eqref{eq:9.3} uses all edge orbits, whereas the inputs
in~\eqref{eq:11.2} keep only patterns of cost at most $nk$. To use the full product we let
$t$ count the marks of \S{}\ref{sec:11.1} just as $z$ counts edge ends. In the star example
there, adding an edge between leaves changes $t^5$ to $t^7$, beyond the cutoff of six.
Deleting a spoke leaves $t^5$, so we still need the degree tests.

On each complete edge value of the network we apply the additive map
\[
 \mathcal C(Q)=\sum_{i=0}^D\sum_{j=0}^{nk}[z^it^j]Q.
\]
This preserves every equality of sums in \S{}\ref{sec:8.1}. We take remainders after
applying $\mathcal C$.

\begingroup
\setlength{\intextsep}{7pt plus 1pt minus 1pt}
\begin{table}[H]
\centering
\caption{We track the cost within each edge until all cycles have passed their degree tests.}
\label{tab:11.1}
\smallskip
\begin{tabular}{@{}l@{\hspace{1.45em}}l@{\hspace{1.45em}}l@{}}\toprule
Operation & Data held fixed & Indices after the step\\\midrule
Input~\eqref{eq:11.2} & --- & $\lambda,\varepsilon,P$\\[1pt]
Split over the grid points $x_C$ & Type, sides, and pattern & $\lambda,\varepsilon,P,x$\\[1pt]
Join the patterns & Type, sides, and $x$ & $\lambda,\varepsilon,x$\\[1pt]
Split over $y$ by~\eqref{eq:9.4} & Type, sides, and $x$ & $\lambda,\varepsilon,x,y$\\[1pt]
Join each pair $(\varepsilon_C,x_C)$ & Type and $y$ & $\lambda,y$\\[1pt]
Join the cycle types by Lemma~\ref{stmt:10.1} & $y$ & $y$\\[1pt]
\bottomrule\end{tabular}
\end{table}
\endgroup

\Needspace{10\baselineskip}
\smallskip\noindent\textit{Splitting the degree tests.} Suppress the common factor
$L/z_\lambda$. In~\eqref{eq:11.2} we choose $x_C\in\mu$ independently for each cycle and
replace its indicator by
\[
 g_C(d)=h^{-1}f_{E_C}(x_C)x_C^d,\qquad f_{E_C}(x)=\sum_{s\in E_C}x^{-s}.
\]
Summing over $x_C$ restores the indicator by~\eqref{eq:10.2}. At a prefix the unchosen
cycles retain their indicators, so the recurrence of \S{}\ref{sec:11.2} gives the sum over
completions.

\Needspace{14\baselineskip}
\smallskip\noindent\textit{Joining the patterns.} At fixed $x$, write
\[
 \Phi_\alpha=\sum_{G\ \mathrm{extending}\ \alpha}
 z^{2|E(G)|}t^{\kappa_\varepsilon(G)}\prod_C x_C^{d_C(G)}
\]
for a pattern prefix $\alpha$, summing over all fixed graphs that extend it. Since the cost
is constant on each pattern, the expression
\[
 \mathcal C\left(\Phi_\alpha\prod_C h^{-1}f_{E_C}(x_C)\right)
\]
sums $V_P(g)$ over all retained completions of $\alpha$, giving zero if there are none. We
can therefore join the patterns in reverse prefix order.

We compute $\Phi_\alpha$ by multiplying the factors for orbits and columns. For a free orbit
we add the weights of including and omitting it, counting marks in both cases. For a decided
orbit we use the chosen weight. An untouched column uses the product of its free factors.
The empty symbol fixes a column, a star sums the weights of all $a$ placements, and a pair
symbol leaves a free suffix after the decided entries.

\smallskip\noindent\textit{Splitting the determinant.} A cycle of length $r$ and degree $s$
costs $rs$ on the low side and $r(n-1)-rs$ on the high side. Put $\eta_+(r)=0$ and
$\eta_-(r)=r(n-1)$. Both costs then have the form $\eta_\varepsilon(r)+\varepsilon rs$, so
at the empty prefix
\begin{equation}\label{eq:11.3}
 \Phi_\varnothing=t^{\sum_C\eta_{\varepsilon_C}(|C|)}
 P_\lambda\bigl(z,(x_Ct^{\varepsilon_C|C|})_C\bigr).
\end{equation}
We split the rows by~\eqref{eq:9.4} with this substitution, keeping the prefactor and the
degree filters on every edge. Even a zero value after applying $\mathcal C$ can split into
nonzero terms.

A high cycle can introduce negative powers of $t$ along the way. Each $x_C$ comes with
$z^{|C|}$ in~\eqref{eq:9.3}, so before the prefactor the absolute exponent of $t$ is at most
the degree in $z$. Modulo $z^{D+1}$ we therefore need only powers of $t$ from $-D$ to $2D$,
including the prefactor. This adds polynomial cost to the calculation in \S{}\ref{sec:10.3}.
We apply the cutoff only after multiplying all the factors of an edge.

\smallskip\noindent\textit{Joining the cycles.} At fixed $y$ the factors in~\eqref{eq:10.1}
separate. Summing over the side and grid point of one cycle of length $r$ gives,
by~\eqref{eq:10.2},
\[
 \begin{aligned}
 &\sum_{\varepsilon=\pm1}t^{\eta_\varepsilon(r)}
   \mathbb E_{x\in\mu}\big[f_{S_\varepsilon}(x)A_r(xt^{\varepsilon r})\big]\\
 &\qquad=\sum_{s\in S} t^{r\min(s,n-1-s)}z^{rs}[v^s]\mathcal A(v;y^r).
 \end{aligned}
\]
Replacing one cycle factor at a time computes every partial sum. Each resulting factor has
cost between zero and $rk$. Once all cycles have been joined, the product has cost at most
$nk$, so summing its cost coefficients amounts to setting $t=1$. This gives $H_r$ for each
cycle of length $r$, and the type join at fixed $y$ gives zero by Lemma~\ref{stmt:10.1}.

\Needspace{4\baselineskip}
\subsection{The space saved by the patterns}
\label{sec:11.4}

To compare the length of a signed copy with the space in the floor positions, we measure
both in terms of the entropy of choosing $x$ edges and $y$ nonedges. For $x,y>0$ put
\[
 \mathcal H(x,y)=x\log\frac{x+y}{x}+y\log\frac{x+y}{y}.
\]
This function is homogeneous of degree one. It increases in each argument, since its
derivative in $x$ is $\log(1+y/x)$ and the other derivative follows by symmetry. For
integral $x,y$ we have
\[
 \mathcal H(x,y)-\log(x+y+1)\le\log\binom{x+y}{x}\le\mathcal H(x,y).
\]
Indeed, in $x+y$ independent trials of success probability $x/(x+y)$, the probability of
exactly $x$ successes is $\binom{x+y}{x}2^{-\mathcal H(x,y)}$. As a largest term in the
distribution it lies between $1/(x+y+1)$ and one.

Our reference value is $B=\mathcal H(M,N-M)$, where $M=nk/2=Np$ is half the cost bound. At
the identity with all vertices on the low side, every graph with $\lfloor M\rfloor$ edges
meets the bound. A fixed-length code distinguishing these graphs before the degree tests
needs $B-O(\log n)$ bits, more than the floor positions can hold for large $k$
(Proposition~\ref{stmt:12.2}). By encoding patterns we save a fixed fraction of $B$, while
\S{}\ref{sec:12} preserves asymptotically all of it. We use the uniform estimates
\begin{equation}\label{eq:11.4}
 B=\Theta(nk\log a),\qquad n\log n=o(B)\quad(k\to\infty).
\end{equation}
The first term in $B$ is $M\log(1/p)$, the second at most $M\log e$ by $\log(1+x)\le x\log
e$ for $x\ge0$. Our block size gives $\log a=\Theta(\log(1/p))$ throughout $0<p\le1/2$. Also
$\log n\le1+\log k+3\log(a+1)$, which gives the second estimate on division by $k\log a$.

\Needspace{5\baselineskip}
\begin{lemma}\label{stmt:11.1}
Put $\theta=23/24$. For every type and side assignment, the number of retained patterns is
at most $2^{12n+\theta B}$. A signed copy has a unique code of length at most $\theta
B+O(n\log n)$ bits, with polynomial-time validation and sign computation.
\end{lemma}

\begin{proof}
For this estimate we count half the cost, so an edge with two low endpoints contributes one.
Let $Q(t)$ sum $t^{\kappa_\varepsilon(G)/2}$ once per pattern before we impose the cost
bound. For a strip column, $Z_a(t)=(1+t)^a-(a-1)t$ counts the singleton just once. Since a
mixed column has cost $a$ for every choice, the factors of $Q$ are as follows.

\begin{center}\begin{tabular}{@{}l@{\hspace{2em}}c@{\hspace{2em}}c@{}}\toprule
Positions & Same side & Mixed\\\midrule
Strip column & $Z_a(t)$ & $Z_a(1)t^{a/2}$\\[1pt]
Outside orbit of size $r$ & $1+t^r$ & $2t^{r/2}$\\[1pt]
\bottomrule\end{tabular}\end{center}

At $t_0=M/(N-M)=p/(1-p)$ the generating function for unrestricted edge sets satisfies
$t_0^{-M}(1+t_0)^N=2^B$. To save a fraction $1-\theta$ of the bits, we evaluate $Q$ at
$t_1=t_0^\theta\ge t_0$ and compare each factor on $r$ positions with $(1+t_0)^{r\theta}$.
Merging the $a$ singleton masks reduces their combined weight from $at_1$ to $t_1$. For
$a\ge3$ this saving lets us bound the entire nonconstant part $Z_a(t_1)-1$ by $a\theta t_0$.

\smallskip\noindent\textit{Columns.} Our block size gives $1/t_0<1/p<(a+1)^3$. Raising to
the power $1/24$ turns the cube into an eighth root, whose tangent at one gives a convenient
linear bound,
\[
 \frac{t_1}{t_0}=t_0^{-1/24}\le(a+1)^{1/8}\le1+a/8.
\]
This bound will let us pay for the larger masks as well. We claim that
\begin{equation}\label{eq:11.5}
 Z_a(t_1)\le(1+t_0)^{a\theta},\qquad
 Z_a(1)t_1^{a/2}\le(1+t_0)^{a\theta}.
\end{equation}

For $a\ge3$, we have $p\le a^{-3}$, so $t_0\le2/a^3$ and $t_1\le(2+a/4)/a^3\le a^{-2}$. The
mixed factor is at most $(2\sqrt{t_1})^a\le1$. In $Z_a(t_1)$ the terms of degree at least
two sum to at most $(at_1)^2\sum_{j\ge2}1/j!\le t_1$. Since $2+a/4\le a\theta$ for $a\ge3$,
we get
\[
 Z_a(t_1)\le1+2t_1\le1+a\theta t_0\le(1+t_0)^{a\theta}.
\]

For $a=2$ there are only three patterns. Here $t_1\le5t_0/4$ and $t_1^2\le
t_0^{3/2}\le(t_0+t_0^2)/2$, since $0<t_0\le1$. Hence
\[
 3t_1\le1+t_1+t_1^2\le(1+t_0)(1+3t_0/4)\le(1+t_0)^{2\theta}.
\]
The first inequality follows from $(1-t_1)^2\ge0$. For the last, the concave function
$(1+t)^{11/12}$ lies above its chord on $[0,1]$, whose slope $2^{11/12}-1$ exceeds $3/4$.

\smallskip\noindent\textit{Outside the strips.} For $r\ge2$ we have $r\theta\ge1$, giving
\[
 2t_1^{r/2}\le1+t_1^r=1+t_0^{r\theta}\le(1+t_0)^{r\theta}.
\]
The remaining single positions lie within blocks, run from short blocks to later vertices,
or join the two points of a transposition. There are at most $4na$ of them, since there are
at most two short blocks. Each contributes at most $1+t_1$, using $2\sqrt{t_1}\le1+t_1$ for
mixed pairs. Since $at_1\le2$ in both ranges, these factors together contribute at most
$(1+t_1)^{4na}\le e^{8n}\le2^{12n}$.

Each retained pattern has cost at most $2M$ and therefore contributes at least $t_1^M$ to
$Q(t_1)$. Multiplying the bounds over all positions, we find that the number
$q_{\lambda,\varepsilon}$ of retained patterns satisfies
\begin{equation}\label{eq:11.6}
 q_{\lambda,\varepsilon}\le t_1^{-M}Q(t_1)
 \le 2^{12n}\big(t_0^{-M}(1+t_0)^N\big)^\theta
 =2^{12n+\theta B}.
\end{equation}

\smallskip\noindent\textit{Encoding a copy.} To count retained completions of a prefix we substitute $t^2$ for $t$ in the table,
restoring the full cost of \S{}\ref{sec:11.3}. An untouched column uses its whole factor.
Here we count patterns, so a star contributes once even though the sum over realizations in
\S{}\ref{sec:11.3} includes all $a$ placements. After the symbol $(i,j)$ we multiply the cost weights of the decided entries by the factors
for the free bits, as in \S{}\ref{sec:11.3}. Summing the coefficients through degree $nk$
gives the count. The degree is at most $D$ and the coefficient sum is at most $2^N$.

These counts give lexicographic ranks and their inverses by successive choices. For
$q_{\lambda,\varepsilon}>0$ patterns we use the bit length of $q_{\lambda,\varepsilon}-1$
(zero bits for one pattern). During the split over $x$ we store the rank of the pattern.
During the join we store the prefix depth and the rank of its first retained completion.
To validate this code we recover that pattern, truncate it at the specified depth, and
check that its rank is the first for this prefix. We omit exactly the nonempty prefixes
with no retained completions. As in \S{}\ref{sec:8.2}, we keep branches even when their
contributions cancel. The root needs no rank and remains even if all patterns exceed the
cost bound.

Besides the fixed data in Table~\ref{tab:11.1} we record the stage and the current
prefixes. From these $O(n\log n)$ bits we compute the cost coefficients. At the start of a
column there are $2+\binom a2$ symbols, and each cycle join has $2h$ choices. Thus the
number of incident edges is polynomial and the copy index costs $O(\log n)$ bits. We check
the fields and zero padding and compute the sign from the incident remainders as in
\S{}\ref{sec:10.3}. The length bound follows from~\eqref{eq:11.6}.
\end{proof}

\Needspace{6\baselineskip}
\section{Finding the witnesses inside the integer parts}
\label{sec:12}

We read a binary word as the rank of a labeled graph with a given number of edges. Its
degrees may lie far outside the allowed set. To adjust them reversibly we save the original
degree vector. The first few strips at the identity provide room for this vector even after
division by $n!$.

\Needspace{4\baselineskip}
\subsection{Storing a graph and a degree vector}
\label{sec:12.1}

We prescribe degree $k$ at vertices $1,\ldots,n-1$. If $nk$ is even, we give vertex $n$
degree $d_*=k$ as well. Otherwise $n$ and $k$ are odd, so some vertex must have even degree.
We take the least even degree in $S$ for $d_*$. If there is none, the answer is zero. With
the sides prescribed by these degrees, vertex $n$ comes last in the strip order whether it
is low or high.

\Needspace{9\baselineskip}
\smallskip\noindent\textit{The initial rows.} We use the first $s$ vertices as rows and
reserve the $T=n-1-s$ middle vertices for the graph. In each initial block we will be able
to permute the $a$ rows independently on $\lfloor k/2\rfloor$ disjoint groups of singleton
columns. To leave room for $T$ base-$n$ digits after division by $L=n!$, we choose the least
multiple $s$ of $a$ for which
\begin{equation}\label{eq:12.1}
 (a!)^{(s/a)\lfloor k/2\rfloor}\ge L n^T.
\end{equation}
Pairing the factors of $a!$ in opposite orders gives $(a!)^2\ge a^a$. Even with $n$ in place
of $T$ on the right, $O(n\log n/(k\log a))$ rows therefore suffice. Rounding up to a
multiple of $a$ adds fewer than $a$ rows and preserves this bound since $ak\le n-1$ and
$\log a\le\log n$. By~\eqref{eq:11.4},
\[
 s/n=O(n\log n/B)=o(1).
\]

We leave the initial vertices independent and join vertex $n$ to all of them if it is high
and to none otherwise. With $\delta$ the indicator that it is high, each initial row still
needs $q=k-\delta$ neighbors, and vertex $n$ needs $d_*-s\delta$. Both numbers lie in
$[0,T]$ for large $k$. Indeed a low last vertex needs at most $k$, while a high one has
$d_*>(n-1)/2>s$ and $d_*-s\le T$.

Reading the middle labels cyclically, we give each initial row in turn the next $q$ labels
as neighbors and then give vertex $n$ the next $d_*-s\delta$ labels (Figure~\ref{fig:12.1}). The numbers $\ell_i$ of
neighbors thus assigned to the middle vertices differ by at most one. So do the remaining
targets $\beta_i=k-\ell_i$. They lie in $[0,T-1]$ since $\ell_i\le(sk+n)/T+1=o(k)$ and
$k\le(n-1)/2$. Their sum is even, since each prescribed edge removes two units from the
degree sum.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
  % At the identity the initial rows are full blocks.  Only the strict
  % upper triangle is used.  The last column belongs to vertex n.
  \node[reading] at (25,12) {Initial};
  \node[reading] at (98,12) {Middle};
  \node at (155,12) {$n$};
  \node[reading,anchor=east] at (-7,-25) {Initial};
  \node[reading,anchor=east] at (43,-96) {Middle};
  \fill[black!7] (50,0) rectangle (146,-50);
  \fill[black!17] (50,0) rectangle (146,-25);
  \draw[black!50,line width=.45pt]
    (0,0) -- (164,0) -- (164,-146) -- (146,-146) -- cycle
    (50,0)--(50,-50)--(164,-50)
    (146,0)--(146,-146)
    (25,-25)--(164,-25);
  \draw[slate,line width=.67pt] (25,0) rectangle (164,-25)
    (50,-25) rectangle (164,-50);
  \node at (16,-8) {$0$};
  \node at (37.5,-13) {$0$};
  \node at (42,-33) {$0$};
  \node at (155,-13) {$\delta$};
  \node at (155,-38) {$\delta$};
  \node[reading] at (98,-13) {First strip};
  \node[reading] at (98,-38) {Next strip};
  \node at (115,-81) {\large $H$};
  \node[reading,rotate=90] at (155,-98) {Prescribed};
  % A local cyclic assignment, shown before and after a single exchange.
  \begin{scope}[xshift=227pt]
    \node[reading] at (72,12) {One block of two rows};
    \foreach \x/\name in {12/A,36/B,60/C,84/D,108/E,132/F}
      \node at (\x,-6) {$\name$};
    \foreach \y in {-16,-88}{
      \begin{scope}[yshift=\y pt]
        \foreach \x in {48,96} \fill[black!14] (\x,0) rectangle ++(24,-36);
        \draw[black!50,line width=.44pt] (0,0) rectangle (144,-36)
          (0,-18)--(144,-18);
        \foreach \x in {24,48,72,96,120} \draw[black!50,line width=.44pt] (\x,0)--(\x,-36);
      \end{scope}
    }
    \foreach \x/\u/\v/\w/\r in {12/1/1/1/1,36/1/1/1/1,60/1/0/0/1,
                                84/1/0/1/0,108/0/1/1/0,132/0/1/0/1}{
      \node at (\x,-25) {$\u$};
      \node at (\x,-43) {$\v$};
      \node at (\x,-97) {$\w$};
      \node at (\x,-115) {$\r$};
    }
    \draw[arrow] (31,-58)--(31,-82);
    \node[reading,anchor=west] at (39,-70) {Swap rows in $C$ and $E$};
    \foreach \x in {12,36} \node at (\x,-138) {$(1,2)$};
    \foreach \x in {60,84,108,132} \node at (\x,-138) {$\star$};
    \node[reading,anchor=east] at (-6,-138) {Pattern};
  \end{scope}
\end{tikzpicture}
\caption{The outlines at left trace two strips of the adjacency matrix. Permuting marks
within the shaded part of either strip leaves $H$ untouched. At right, two rows take
$A,B,C,D$ and then $E,F,A,B$ in cyclic order. Swapping the rows in columns $C$ and $E$
preserves both row sums, all column sums, and the pattern.}
\label{fig:12.1}
\end{figure}

\smallskip\noindent\textit{Permuting the singletons.} Each initial block reads $aq$
consecutive labels. At most $\max(0,aq-T)$ distinct labels occur more than once. Hence each
row has at least
\[
 q-\max(0,aq-T)=\min\{q,T-(a-1)q\}\ge\lfloor k/2\rfloor
\]
singleton columns. Indeed $(a-1)k\le(n-1)/2$ for $a=2$ by the bound on $k$, and for $a\ge3$
by $a^3k\le n-1$ from \S{}\ref{sec:11.2}. Also $T\ge3(n-1)/4$ for large $k$. We form
$\lfloor k/2\rfloor$ disjoint groups of columns, taking one singleton from each row per
group. In each group we can assign the $a$ marks bijectively to the $a$ rows in any order. This
preserves all row and column sums, hence all degrees, and leaves the pattern unchanged. For
example, permuting the marks in columns 1, 3, and 5 of Figure~\ref{fig:11.1} gives $3!=6$ of
the 12 realizations with the displayed counts.

\Needspace{8\baselineskip}
\smallskip\noindent\textit{The floor position.} Given a middle graph $H$ with degrees
$\beta_i$, we adjoin the prescribed edges to obtain a passing realization of a pattern $P$.
Each vertex contributes at most $k$ marks, so the cost is at most $nk$ and we retain $P$
in~\eqref{eq:11.2}. We separate the choices of rows for the stars into two groups, those in
the initial strips and those in all later strips. Each strip affects only its own row
degrees (\S{}\ref{sec:11.2}), so the passing assignments form a Cartesian product. Write
$A_P$ and $B_P$ for the numbers of passing choices in the two groups, respectively.

At the identity $z_\lambda=L$, so~\eqref{eq:11.2} gives $W_P=A_P B_P$. The permutations
in~\eqref{eq:12.1} act entirely within the initial strips, giving $A_P\ge Ln^T$.
Consequently
\[
 \lfloor W_P/L\rfloor\ge n^T B_P.
\]
We use the recurrence of \S{}\ref{sec:11.2} to rank the later assignment among the $B_P$
passing choices, starting at zero. Within the pattern $P$, the rank $r$ encodes $H$. We
reserve a block of $n^T$ positions for each rank and use the offset $0\le j<n^T$ to encode
the $T$ base-$n$ digits. The resulting position is $n^T r+j$.

Division with remainder recovers $r$ and $j$. After checking the type, sides, and rank
range, we unrank the later assignment and restrict to the middle vertices. This recovers
every edge of $H$, since each star in an initial strip touches an initial vertex. Some later
assignments may change a prescribed edge at vertex $n$. Their ranks simply leave unused
positions, which we detect by repeating the forward map in Lemma~\ref{stmt:12.1}.

\Needspace{9\baselineskip}
\subsection{Transferring degrees by reflection}
\label{sec:12.2}

\Needspace{5\baselineskip}
\begin{lemma}\label{stmt:12.1}
Put $M_T=\tfrac12\sum_i\beta_i$. There is a polynomial-time injection from all labeled
$M_T$-edge graphs on the middle vertices into the floor positions of \S{}\ref{sec:12.1}. Its
image can be recognized and the injection inverted in polynomial time.
\end{lemma}

\begin{proof}
We save the starting degrees in label order as the $T$ base-$n$ digits. Whenever the current
degrees $d_i$ differ from the targets, we choose the least label $u$ with $d_u>\beta_u$ and
the least label $v$ with $d_v<\beta_v$. Both exist because the sums agree. We can settle at
least one of these vertices by transferring
\[
 c=\min\{d_u-\beta_u,\beta_v-d_v\}
\]
units of degree from $u$ to $v$. Since the targets differ by at most one, $d_u-d_v\ge 2c-1\ge c$.

\Needspace{7\baselineskip}
In label order, list the vertices other than $u,v$ adjacent to exactly one of them. Write
$+$ for adjacency to $u$ and $-$ for adjacency to $v$. The sum of the signs is $d_u-d_v$, so
the walk of partial sums must reach $c$. We exchange the adjacencies of $u$ and $v$ up to
and including its first visit to $c$. This reverses the signs in that prefix, transferring
$c$ units while preserving all other degrees and the ordered list of exclusive neighbors.
The reflected walk first reaches $-c$ at the same position, which identifies the inverse
move (Figure~\ref{fig:12.2}).

\begin{figure}[!htbp]
\centering
\scalebox{1.12}{%
\begin{tikzpicture}[paper]
  \foreach \shift in {0,183}{
    \begin{scope}[xshift=\shift pt]
      \draw[black!35,line width=.45pt] (-4,0)--(136,0);
      \draw[black!55,dashed,line width=.45pt] (66,-33)--(66,35);
      \node[anchor=east] at (-7,0) {$0$};
    \end{scope}
  }
  \draw[line width=1.08pt] (0,0)--(22,-14)--(44,0)--(66,14);
  \draw[line width=.75pt] (66,14)--(88,0)--(110,14)--(132,28);
  \draw[line width=1.08pt] (183,0)--(205,14)--(227,0)--(249,-14);
  \draw[line width=.75pt] (249,-14)--(271,-28)--(293,-14)--(315,0);
  \foreach \x/\y in {0/0,22/-14,44/0,88/0,110/14,132/28,183/0,205/14,227/0,271/-28,293/-14,315/0}
     \fill[ink] (\x,\y) circle (1.45pt);
  \foreach \x/\y in {66/14,249/-14}
     \draw[line width=.85pt,fill=white] (\x,\y) circle (2.65pt);
  \node[fill=white,inner sep=1.6pt] at (66,26) {$+1$};
  \node[fill=white,inner sep=1.6pt] at (249,-27) {$-1$};
  \foreach \i/\sign in {0/-,1/+,2/+,3/-,4/+,5/+,6/+,7/-,8/-,9/-,10/+,11/+}
    \node at ({11+22*\i+51*floor(\i/6)},45) {$\sign$};
  \draw[edge] (144,8)--(161,8);
\end{tikzpicture}%
}
\caption{For $c=1$ the first three signs $-,+,+$ become $+,-,-$. The remaining signs stay
fixed, so the rest of the walk moves down by two. The first visit to $-1$ on the right
identifies the prefix to reflect back.}
\label{fig:12.2}
\end{figure}

\Needspace{7\baselineskip}
Each transfer brings at least one vertex permanently to its target. After at most $T-1$
transfers we can store the resulting graph with the saved digits as in \S{}\ref{sec:12.1}.

For inversion we first recover the graph and digits, checking that the digits lie in
$[0,T-1]$ and sum to $2M_T$. The digits and targets determine the transfers $(u,v,c)$ by
degree updates alone. We undo them in reverse order using the first visits to $-c$. We check
that each visit exists, that the recovered graph has the recorded degrees, and that the
forward map returns the given position.
\end{proof}

\Needspace{4\baselineskip}
\subsection{Comparing the two lengths}
\label{sec:12.3}

\begin{proof}[Proof of Theorem~\ref{stmt:1.3}]
Put $N_T=\binom T2$ and $b=\lfloor\log\binom{N_T}{M_T}\rfloor$. We read a $b$-bit word as a
rank among the $M_T$-edge graphs and apply Lemma~\ref{stmt:12.1}. Binomial coefficients
count completions of each prefix of the edge list, so ranking and its inverse take
polynomial time. On inversion we also check that the recovered rank is below $2^b$.

At each middle vertex we have used $\ell_i$ neighbors and $s+1-\ell_i$ nonneighbors outside
the middle graph. As fractions of $k$ and $n-1-k$, respectively, both losses are
$O(s/n+1/k)=O(n\log n/B)$ by the bound on $\ell_i$ and~\eqref{eq:11.4}. The fraction of
vertices lost satisfies the same estimate. Summing the remaining numbers of neighbors and
nonneighbors and halving gives
\[
 \min\left\{\frac{M_T}{M},\frac{N_T-M_T}{N-M}\right\}
 \ge 1-O(n\log n/B).
\]
By monotonicity and homogeneity of $\mathcal H$ and the binomial estimate of \S{}\ref{sec:11.4},
\begin{equation}\label{eq:12.2}
 b\ge\mathcal H(M_T,N_T-M_T)-O(\log n)\ge B-O(n\log n).
\end{equation}

By Lemma~\ref{stmt:11.1} each signed copy needs at most $\theta B+O(n\log n)$ bits. Since
$\theta<1$ and $n\log n=o(B)$, the codes fit for all sufficiently large $k$, uniformly in
$n$ and $S$. Padding to length $b$ and applying Lemma~\ref{stmt:8.2} to~\eqref{eq:11.2}
gives exactly $R(n,S)$ accepting witnesses.

For smaller $k$ we use the canonization verifier of \S{}\ref{sec:11.1}. The existence of an
absolute cutoff suffices, since it bounds the exponent in that algorithm by a constant and
lets us pad both branches with zeros to a common polynomial witness length.
\end{proof}

\Needspace{9\baselineskip}
\begin{remark}[Choosing the verifier]
We can choose between the two verifiers from $n$ and $S$ alone, without knowing the cutoff.

After the elementary cases and complementation in \S{}\ref{sec:11.1}, we use canonization
for $n<4$ or $k=0$. Otherwise we apply the parity test in \S{}\ref{sec:12.1} and search for
the least multiple $s$ of $a$ satisfying~\eqref{eq:12.1} with $T\ge1$. We check that the
prescribed row lengths are feasible, that each initial row has at least $\lfloor k/2\rfloor$
singleton columns in its block, and that the targets lie in $[0,T-1]$, differ by at most
one, and have even sum. If the search or any of these checks fails, we use canonization.

When the checks succeed, let $w$ be the total padded width of all fields of a signed copy
except the pattern rank. We reserve $n$ entries each for the type, sides, and $x$, and $n+1$
for $y$. The entries, stage, prefix depths, and copy index each have polynomially many
possible values, so $w=O(n\log n)$.

We use the carry verifier when $b\ge w$ and the bound in~\eqref{eq:11.6} fits in the
remaining space, that is, $2^{12n+\theta B}\le 2^{b-w}$. We can test this by integer
arithmetic even when $M=nk/2$ is a half-integer. Since $2^{2B}=(1+t_0)^{2N}t_0^{-nk}$ and
$\theta=23/24$, raising both sides to the power $48$ gives
\[
 2^{576n}\big((1+t_0)^{2N}t_0^{-nk}\big)^{23}\le 2^{48(b-w)}.
\]
Clearing denominators leaves integers of polynomial bit length. We reserve $b-w$ bits for
the rank, validate it using the exact completion counts, and require zero padding in unused
fields.

If the comparison fails, we use canonization. By~\eqref{eq:11.4} and~\eqref{eq:12.2}, $b-w\ge B-O(n\log n)$
exceeds $12n+\theta B$ for all sufficiently large $k$, so canonization occurs only at
bounded $k$.
\end{remark}

\Needspace{36\baselineskip}
\subsection{How much space is available?}
\label{sec:12.4}

The next upper bound is not needed for Theorem~\ref{stmt:1.3}. It explains why the encoding
in \S{}\ref{sec:11.4} groups graphs into patterns.

\begin{proposition}[available floor positions]\label{stmt:12.2}
For nonempty $S$ with $k>0$, let $J_{\mathrm{floor}}$ count the floor positions over all
types, sides, and retained patterns in~\eqref{eq:11.2}. Then
\[
 J_{\mathrm{floor}}\le R(n,S)\le \frac{2^n}{n!}\prod_{j=0}^{n-1}(2^{B/n}+j)
 \le \frac{2^{B+n}}{n!}\exp(N2^{-B/n}).
\]
As $k$ grows through instances passing the parity check of \S{}\ref{sec:12.1},
\[
 B-O(n\log n)\le b\le\log J_{\mathrm{floor}}\le\log R(n,S)
 \le B-\log(n!)+n+o(1).
\]
\end{proposition}

\begin{proof}
Summing $\lfloor W_P/L\rfloor\le W_P/L$ gives the first inequality. To bound $R(n,S)$,
consider a permutation of type $\lambda$ with $\ell=\ell(\lambda)$ cycles. Fix the sides and
choose one representative per cycle. If $K$ counts the marks at these representatives, give
the fixed graph weight $t_0^{K/2}$, where $t_0=p/(1-p)$.

Every orbit of pairs between cycles meets both representatives. Within a cycle each orbit
meets its representative twice, except for the orbit of antipodal pairs in an even cycle.
Each ordinary orbit therefore uses at least two of the $\ell(n-1)$ incidences at the
representatives, so there are at most $\ell(n-1)/2$ such orbits. For endpoints on the same
side, one choice marks at least two incidences and the other marks none. On opposite sides
either choice marks at least one. In both cases the weights of the two choices sum to at
most $1+t_0$, since $2\sqrt{t_0}\le1+t_0$.

Each even cycle contributes one exceptional orbit, so there are at most $n-\ell$ of them.
Each contributes a factor of at most two. An admissible graph with the prescribed sides has
$K\le\ell k$, so it weighs at least $t_0^{\ell k/2}$. Including all $2^\ell$ choices of
sides bounds the number of admissible fixed graphs by
\[
 2^\ell 2^{n-\ell} t_0^{-\ell k/2}(1+t_0)^{\ell(n-1)/2}=2^n 2^{\ell B/n}.
\]

Inserting a new label into a permutation on $j$ labels either starts a cycle or places it
after one of the $j$ existing labels in its cycle. Summing over permutations thus gives the
product in the statement after division by $n!$. Factoring out $2^{B/n}$ from each factor
and using $1+x\le\exp(x)$ gives the exponential bound.

By~\eqref{eq:11.4}, $N2^{-B/n}=o(1)$. The lower bounds follow from~\eqref{eq:12.2} and the
injection of all $2^b$ words into the floor positions.
\end{proof}

\Needspace{11\baselineskip}
\smallskip\noindent\textit{Why group the graphs?} At the identity with all vertices on the low side, the cost is twice the number of edges. A
separate code for every graph meeting the cost bound must therefore distinguish at least
$\binom{N}{\lfloor M\rfloor}$ possibilities. By the binomial estimate in \S{}\ref{sec:11.4},
\[
 \log\binom{N}{\lfloor M\rfloor}=B-O(\log n).
\]
Indeed, rounding $M$ down changes $\mathcal H(M,N-M)$ by at most $\log N$, since its
derivative with respect to $M$ is $\log((N-M)/M)$ on this interval. For large $k$, the
$\log(n!)$ term in Proposition~\ref{stmt:12.2} makes these graphs more numerous than all the
floor positions combined. A pattern lets us count many realizations with a single code.

\clearpage
\section{Further questions}
\label{sec:13}

\smallskip\noindent\textit{How large must the graphs be?} The gap between the $\log^2\ell$
threshold of \S{}\ref{sec:1.2} and the $\ell^{O(\xi r^2)}$ bound of \S{}\ref{sec:7} comes in
part from using padding twice. Could we reduce the query orders by recovering the table of
gcd sums directly from ordinary graph counts, bypassing $F(N,C)$?

\smallskip\noindent\textit{Regular graphs.} Excluding just degree zero preserves
completeness by Corollary~\ref{stmt:1.5}. What happens when only one degree is allowed? With
$n$ and $k$ in unary, is counting unlabeled $k$-regular graphs $\#\mathrm P_1$-hard under
polynomial-time nonadaptive reductions?

\smallskip\noindent\textit{Prescribing a degree multiset.} Suppose the input gives the
degree multiplicities $m_0,\ldots,m_{n-1}$ with $\sum_d m_d=n$. Does counting unlabeled
graphs with these multiplicities belong to $\#\mathrm P$? In Theorem~\ref{stmt:1.3} each
cycle can test its degree independently. Prescribing the multiplicities links those tests
across cycles. It also removes the freedom in \S{}\ref{sec:12} to choose one nearly regular
degree sequence as a source of witnesses.

\smallskip\noindent\textit{Which other actions admit the two arguments?} For directed graphs
without loops the edges between cycles of lengths $a,b$ form $2\gcd(a,b)$ orbits, and the
edges within a cycle of length $a$ form $a-1$ orbits. The arithmetic recording intersections
therefore survives a change of action. For uniform hypergraphs, can we both recover
incidence data from the counts and pass from fixed hypergraphs to weighted colorings by
identities whose individual terms have short descriptions?

\appendix
\Needspace{6\baselineskip}
\section{Two weighted counts of derangements}
\label{sec:A}

Adding fixed points in \S{}\ref{sec:3} let us separate the contributions of permutations
with different numbers of cycles. If the query already specifies that number, the hardness
argument survives even when fixed points are forbidden.

Let $\mathcal D_{v,c}$ be the permutations of $[v]$ without fixed points and with exactly
$c$ cycles. Put
\[
 D_{v,c}=\sum_{\sigma\in\mathcal D_{v,c}}2^{e(\sigma)},\qquad
 Z_{v,c}=\sum_{\sigma\in\mathcal D_{v,c}}2^{G(\sigma)} .
\]
Both functions are $\#\mathrm P_1$-complete under $\le_{\mathrm{tt}}^p$. For membership, a
witness gives the permutation in a unique encoding and one bit for every eligible edge
orbit. All orbits are eligible for $D$, while for $Z$ we use only those joining different
cycles. Thus for $Z$ the gcd sums between distinct cycles alone suffice for hardness.

For hardness we can begin with the second application of padding in \S{}\ref{sec:4.2}, using
$D_{N,C}/N!$ or $Z_{N,C}/N!$ in place of $F(N,C)$. We now require exactly $C$ parts, all of
size at least two. Removing or restoring copies of $M\ge2$ preserves the size restriction
and changes the number of parts along with the number of slots. Since every target
in~\eqref{eq:4.3} already has exactly $K$ parts, all even and hence at least two, the proof
for $D$ goes through unchanged.

For $Z$ we replace $e$ by $G$ and $E_M(k)$ by $M\binom k2$. The cross-orbit case of
Lemma~\ref{stmt:2.2} gives~\eqref{eq:2.6} directly. In \S{}\ref{sec:4.2} we omit the factor
$2^{-V/2}$ because the exponent already counts only cross orbits. Both tables therefore
supply~\eqref{eq:4.1}, and hardness follows from \S{}\S{}\ref{sec:5}--\ref{sec:6}.

\clearpage
\Needspace{6\baselineskip}
\section{The Lean formalization}
\label{sec:B}

To compare a statement with its Lean proof, start with the declaration listed in
Table~\ref{tab:B.1}. For example, Lemma~\ref{stmt:2.2} gives two bounds.
In \leaninline{ResidualLoss.lean}, \leaninline{residual\_loss} bounds the loss for all edge orbits.
The second declaration, \leaninline{residual\_cross\_loss}, does so for orbits between distinct
cycles. Both allow singleton parts and vacant slots.

\smallskip\noindent\textit{Definitions.} \leaninline{Specification.lean} defines the objects and complexity classes. In the namespace \leaninline{UnlabelledGraphs}, the relation \leaninline{isomorphism n} identifies two simple graphs on \leaninline{Fin n} precisely when they are isomorphic. The sequence counts the elements of this quotient.

\par\smallskip\noindent\hspace{1.25em}\begin{minipage}{0.961\linewidth}\footnotesize\ttfamily\raggedright
noncomputable~def~u~(n~:~$\mathbb N$)~:~$\mathbb N$~:=~Nat.card~(Quotient~(isomorphism~n))\par
\smallskip
abbrev~SharpP${}_{1}$~:=~SharpP~encUnary\par
\smallskip
def~FP${}_{1}$~:~Set~($\mathbb N$~$\to$~$\mathbb
N$)~:=~\{f~$\mid$~ComputableInPolyTime~f~encUnary~encNat\}\par
\end{minipage}\par\smallskip

The encoding \leaninline{encUnary} represents $n$ by $n$ ones, while \leaninline{encNat}
represents an integer by its binary digits. Thus $\mathrm{FP}_1$ is the class
$\mathrm{FP}$ of \S{}\ref{sec:1} restricted to unary inputs, with running time polynomial
in $n$. In the reduction below the input alone determines the list of queries. The decoder
receives the replies in query order, with the bit length of each reply bounded by a
polynomial in the original input length.

\par\smallskip\noindent\hspace{1.25em}\begin{minipage}{0.961\linewidth}\footnotesize\ttfamily\raggedright
def~Reduces~(f~g~:~$\mathbb N$~$\to$~$\mathbb N$)~:~Prop~:=\par
~~$\exists$~(queries~:~$\mathbb N$~$\to$~List~$\mathbb N$)~(decode~:~$\mathbb
N$~$\times$~List~$\mathbb N$~$\to$~$\mathbb N$)~(p~:~Polynomial~$\mathbb N$),\par
~~~~ComputableInPolyTime~queries~encUnary~(encList~encUnary)~$\land$\par
~~~~ComputableInPolyTime~decode~(encProd~encUnary~(encList~encNat))~encNat~$\land$\par
~~~~($\forall$~n,~$\forall$~q~$\in$~queries~n,~(encNat~(g~q)).length~$\le$~p.eval~n)~$\land$\par
~~~~$\forall$~n,~decode~(n,~(queries~n).map~g)~=~f~n\par
\end{minipage}\par\smallskip

\smallskip\noindent\textit{Main statements.} The predicate \leaninline{W1} requires one deterministic multitape machine to output the binary answer within polynomial time on unary input.

\par\smallskip\noindent\hspace{1.25em}\begin{minipage}{0.961\linewidth}\footnotesize\ttfamily\raggedright
def~W1~(f~:~$\mathbb N$~$\to$~$\mathbb N$)~:~Prop~:=\par
~~$\exists$~(k~:~$\mathbb N$)~(Q~:~Type)~(\_~:~Finite~Q)~(machine~:~MultiTapeTM~k~Bool~Q)\par
~~~~(time~:~$\mathbb N$~$\to$~$\mathbb N$),~PolynomiallyBounded~time~$\land$~$\forall$~n,\par
~~~~~~let~result~:=~machine.runFrom~(machine.initCfg~(List.replicate~n~true))~(time~n)\par
~~~~~~result.state~=~none~$\land$~result.output~=~(f~n).bits\par
\end{minipage}\par\smallskip

The following declarations in \leaninline{Solution.lean} combine the two halves of Theorem~\ref{stmt:1.1} and give both equivalences in Corollary~\ref{stmt:1.2}.

\par\smallskip\noindent\hspace{1.25em}\begin{minipage}{0.961\linewidth}\footnotesize\ttfamily\raggedright
theorem~completeness~:~u~$\in$~SharpP${}_{1}$~$\land$~$\forall$~f~$\in$~SharpP${}_{1}$,~Reduces~f~u~:=\par
~~$\langle$membership,~hardness$\rangle$\par
\smallskip
theorem~wilf~:~u~$\in$~FP${}_{1}$~$\leftrightarrow$~SharpP${}_{1}$~$\subseteq$~FP${}_{1}$~:=\par
~~GraphCounting.Wilf.wilf\_iff\par
\smallskip
theorem~conjecture~:~$\neg$~W1~u~$\leftrightarrow$~$\neg$~SharpP${}_{1}$~$\subseteq$~FP${}_{1}$~:=\par
~~GraphCounting.Wilf.no\_W1\_iff\par
\end{minipage}\par\smallskip

For Theorem~\ref{stmt:1.3}, \leaninline{DegreeSpecification.lean} defines \leaninline{degreeCount} on the same quotient.
A class qualifies if every vertex of every representative has an allowed degree. The input
mask has length $n$, and bit $d$ indicates whether degree $d$ is allowed.

\par\smallskip\noindent\hspace{1.25em}\begin{minipage}{0.961\linewidth}\footnotesize\ttfamily\raggedright
noncomputable~def~R~(mask~:~List~Bool)~:~$\mathbb N$~:=\par
~~degreeCount~mask.length~(fun~d~$\Rightarrow$~mask[d]?~=~some~true)\par
\smallskip
theorem~allowed\_degrees~:~R~$\in$~SharpP~encBits\par
\end{minipage}\par\smallskip

In \leaninline{DegreeSolution.lean} one verifier and one witness polynomial serve all masks.
Corollary~\ref{stmt:1.4} covers both unary pairs and the single unary index $\binom{n+k+1}{2}+k$.
In Corollary~\ref{stmt:1.5}, \leaninline{first\_difference} states $a_0=1$ and $u_{n+1}=a_{n+1}+u_n$, avoiding
truncated subtraction.

\smallskip\noindent\textit{Scope.} The proof of Theorem~\ref{stmt:1.3} uses the absolute cutoff in
\S{}\ref{sec:12.3}. The optional search for a verifier without knowing the cutoff, the
$\mathrm E=\mathrm{NE}$ consequence in the introduction, and the observation about
$O(\log^2\ell)$ query orders in \S{}\ref{sec:1.2} lie outside the formalization.

\clearpage
\noindent\textit{Guide to the proofs.} For Lemma~\ref{stmt:2.1}, \leaninline{layersBatch\_interval} specifies which samples the decoder
uses, while \leaninline{layersBatch\_values} identifies the answers for every loss. The two
declarations for Theorem~\ref{stmt:6.1} give the incidence identity and its consequence
for any sequence from which the tables can be recovered.

\begin{table}[H]
\centering
\caption{Where to find each result in the Lean sources.}
\label{tab:B.1}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabularx}{\linewidth}{@{}l>{\ttfamily}l>{\raggedright\arraybackslash\ttfamily}X@{}}
\toprule
Result & \normalfont File & \normalfont Declarations\\
\midrule
Theorem~\ref{stmt:1.1} & Solution & membership, hardness, completeness\\
Corollary~\ref{stmt:1.2} & Solution & wilf, conjecture\\
Theorem~\ref{stmt:1.3} & DegreeSolution & allowed\_degrees\\
Corollary~\ref{stmt:1.4} & DegreeSolution & degree\_counts\\
Corollary~\ref{stmt:1.5} & DegreeSolution & first\_difference\\
\addlinespace[3pt]
Lemma~\ref{stmt:2.1} & CappedTables & layersBatch\_interval, layersBatch\_values\\
Lemma~\ref{stmt:2.2} & ResidualLoss & residual\_loss, residual\_cross\_loss\\
Proposition~\ref{stmt:3.1} & CappedTables & capsBatch\_interval, capsBatch\_values\\
Lemma~\ref{stmt:4.1} & TwoBases & read\_two\_bases, two\_bases\_unique\\
Lemma~\ref{stmt:4.2} & ClassTable & full\_table, mass\\
Lemma~\ref{stmt:5.1} & IncidenceBatch & full\_incidence\_table\\
Theorem~\ref{stmt:6.1} & HeadPresentation & incidence\_counts\\
 & IncidenceHardness & hard\_of\_full\_tables\\
\addlinespace[3pt]
Lemma~\ref{stmt:8.1} & LocalDivision & mul\_carry, carry\_bound, local\_division\_int\\
Lemma~\ref{stmt:8.2} & LocalDivisionVerifier & witnesses, count\_eq\\
Lemma~\ref{stmt:9.1} & Insertion & cycle\_insertion\\
Proposition~\ref{stmt:9.2} & InsertionGraphs & fixed\_graph\_determinant\\
Lemma~\ref{stmt:10.1} & CostCutoff & selected\_sum\_zero\\
 & ColoringPrefix & selectedPrefix\_eq, selectedPrefix\_time\\
\addlinespace[3pt]
Lemma~\ref{stmt:11.1} & InsertionStripEntropy & pattern\_count\\
 & DegreeShortReader & short\_code\\
Lemma~\ref{stmt:12.1} & DegreeReserveInjection & injection, inverse\_injection\\
 & DegreeReserveView & writeFloor\_eq, readFloor\_eq\\
Proposition~\ref{stmt:12.2} & InsertionUpperLimit & proposition\_12\_2, log\_positions, error\_zero\\
 & DegreeWindow & large\_window\\
\addlinespace[3pt]
Appendix~\ref{sec:A} & Theorem & derangement\_unary\_complete\\
\bottomrule
\end{tabularx}
\end{table}

\leaninline{Solution} is in the project root and \leaninline{DegreeSolution} is in \leaninline{experiments/lee}.
The remaining files are in \leaninline{GraphCounting/Wilf}. We omit the \leaninline{.lean} extension
and the namespace prefixes.

\smallskip\noindent\textit{Checking the proofs.} The files \leaninline{lean-toolchain} and \leaninline{lake-manifest.json} pin Lean 4.37.0,
Mathlib~\cite{mathlib}, CSLib~\cite{cslib}, and CSLib Frontier~\cite{cslib-frontier}.
For \S{}\ref{sec:11.1}, \leaninline{experiments/lee/prepare.py} reads Lee's sources~\cite{lee} at the cited revision,
applies the exact line edits in \leaninline{lean437.json}, and checks the resulting file hashes.

In a fresh Linux checkout with bubblewrap, run
\leaninline{make comparator GRAPH\_ISO=path}, where \leaninline{path} names a checkout of Lee's repository.
Lake compares the eight declarations in the first five rows of Table~\ref{tab:B.1} with
\leaninline{Challenge.lean}, checks their axioms, and replays the proofs with six checkers.
Both sides use the definitions above.

Run \leaninline{make check-all GRAPH\_ISO=path} to check the supporting results and trace the proof dependencies.
For example, \leaninline{ProofRoutes.lean} checks the use of the diagonal construction in \S{}\ref{sec:6},
and \leaninline{AuditPlacement.lean} checks the use of canonization and all five stages of Table~\ref{tab:11.1}.

The SHA-256 digest of \leaninline{LEAN-SHA256SUMS} identifies the source files, build
instructions, and dependency pins used here.
{\par\smallskip\centering\footnotesize\ttfamily 045b3601fc99aecb0a4cdbe474f7aaf6975fc43406ce8441552cdc0070640080\par}

\clearpage
\Needspace{6\baselineskip}
\section{Notation at a glance}
\label{sec:C}
\small

\smallskip\noindent\textbf{Graph orbits and padding
(\S{}\S{}\ref{sec:1}--\ref{sec:3})}\par\smallskip

\par\noindent\begin{tabularx}{\linewidth}{@{}p{.218\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
$u_n,\ I_n$ & Graph count and identity contribution $2^{\binom n2}/n!$.\\[1.35pt]
$\lambda,\ b_j(\lambda),\ \ell(\lambda)$ & Cycle type, number of parts of size $j$, and total number of parts.\\[1.35pt]
$z_\lambda$ & Order of the centralizer, $\prod_j j^{b_j(\lambda)}b_j(\lambda)!$.\\[1.35pt]
$G(\lambda),\ H(\lambda)$ & Edge orbits between cycles and within cycles, respectively.\\[1.35pt]
$e(\lambda),\ F_\lambda$ & Total number of edge orbits and number $2^{e(\lambda)}$ of fixed graphs.\\[1.35pt]
$F(N,C)$ & Burnside sum restricted to types on $N$ vertices with at most $C$ cycles.\\[1.35pt]
$M,\ \rho,\ \delta$ & Added cycle length, offset $N-MC$, and loss $MC-g_M(\lambda)$.\\[1.35pt]
$g_M(\lambda),\ E_M(t)$ & Cross orbits with one new cycle and orbits among $t$ new cycles.\\[1.35pt]
$P_\delta,\ J,\ R$ & Polynomial at loss $\delta$, cutoff, and common multiplier in~\eqref{eq:2.7}.\\[1.35pt]
\bottomrule\end{tabularx}\par\medskip

\smallskip\noindent\textbf{From cycles to a computation
(\S{}\S{}\ref{sec:4}--\ref{sec:7})}\par\smallskip

\par\noindent\begin{tabularx}{\linewidth}{@{}p{.218\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
$k_i,\ s_i,\ G_{ij}$ & Class sizes, sums of parts, and gcd sums in table~\eqref{eq:4.1}.\\[1.35pt]
$K,\ B,\ L$ & Total number of parts, bound on class totals, and spacing factor $4rB^2$.\\[1.35pt]
$r,\ w_i,\ M$ & Number of classes, marker for class $i$, and composite length in~\eqref{eq:4.2}.\\[1.35pt]
$d,\ p_A$ & Ground-set size and product of the primes assigned to the elements of $A$.\\[1.35pt]
$J_U$ & Number of intersecting pairs of two-sets with both labels in $U$.\\[1.35pt]
$\mathcal T(d,\eta)$ & Number of labelings with incidence data $\eta$.\\[1.35pt]
$\ell,\ m,\ T_{ij}$ & Unary input length, side of the computation grid, and tile in position $(i,j)$.\\[1.35pt]
$\xi$ & Grid growth exponent, with $m=O(\ell^\xi)$ in \S{}\ref{sec:7}.\\[1.35pt]
\bottomrule\end{tabularx}\par\medskip

\smallskip\noindent\textbf{Division and colorings
(\S{}\S{}\ref{sec:8}--\ref{sec:10})}\par\smallskip

\par\noindent\begin{tabularx}{\linewidth}{@{}p{.218\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
$L,\ W_\lambda,\ C_n$ & Group order $n!$, contribution to the numerator, and total of the fractional parts.\\[1.35pt]
$r(e),\ c(v)$ & Remainder on an edge and signed carry at a node.\\[1.35pt]
$N,\ D$ & Number of possible edges $\binom n2$ and twice this number.\\[1.35pt]
$z,\ x_C,\ X_C$ & Edge-end and cycle-degree markers, with $X_C=x_Cz^{\lvert C\rvert}$.\\[1.35pt]
$J,\ U$ & Reversal and weighted cyclic shift in Lemma~\ref{stmt:9.1}.\\[1.35pt]
$B_j,\ \mathcal D_f,\ T$ & Cycle products, determinant with symmetric columns, and matrix in~\eqref{eq:9.3}.\\[1.35pt]
$\Psi,\ \mathcal A$ & Laurent polynomial in~\eqref{eq:9.3} and series for one cycle in~\eqref{eq:10.1}.\\[1.35pt]
$A,\ \mu,\ G(y)$ & Coefficient ring, grid of powers of $\omega$, and common factor at tuple $y$.\\[1.35pt]
$P_\lambda,\ A_r,\ H_r$ & Graph enumerator, factor for one cycle of length $r$, and power sum of color weights.\\[1.35pt]
\bottomrule\end{tabularx}\par\medskip

\smallskip\noindent\textbf{Allowed degrees and encoding
(\S{}\S{}\ref{sec:11}--\ref{sec:12})}\par\smallskip

\par\noindent\begin{tabularx}{\linewidth}{@{}p{.218\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
$S,\ S_+,\ S_-$ & Allowed degrees and their low and high parts.\\[1.35pt]
$k,\ \kappa_\varepsilon(G)$ & Maximum distance to the nearer endpoint and cost for a choice of sides.\\[1.35pt]
$P,\ V_P,\ W_P$ & Pattern, sum of degree weights over its realizations, and input to Lemma~\ref{stmt:8.1}.\\[1.35pt]
$t,\ \mathcal C,\ \Phi_\alpha$ & Cost variable, coefficient sum, and graph enumerator for a pattern prefix in
\S{}\ref{sec:11.3}.\\[1.35pt]
$p,\ M,\ a$ & Ratio $k/(n-1)$, half the cost bound ($nk/2$), and block size.\\[1.35pt]
$\mathcal H(x,y),\ B,\ \theta$ & Entropy, reference value $\mathcal H(M,N-M)$, and exponent $23/24$.\\[1.35pt]
$t_0,\ t_1$ & Weights $p/(1-p)$ and $t_0^\theta$ in the pattern estimate.\\[1.35pt]
$A_P,\ B_P$ & Passing assignments in the initial and later strips, respectively.\\[1.35pt]
$d_*,\ s,\ T$ & Degree of vertex $n$, number of initial rows, and number of middle vertices.\\[1.35pt]
$\beta_i,\ N_T,\ M_T$ & Targets and numbers of possible and chosen edges on the middle vertices.\\[1.35pt]
$b,\ w$ & Bits available in floor positions and width of all fields except the rank.\\[1.35pt]
$J_{\mathrm{floor}}$ & Total number of floor positions in~\eqref{eq:11.2}.\\[1.35pt]
\bottomrule\end{tabularx}\par

\medskip

\clearpage
\normalsize
\begin{thebibliography}{99}

\bibitem{babai-luks}
L\'{a}szl\'{o} Babai and Eugene M. Luks,
\href{https://ix.cs.uoregon.edu/~luks/CanLabel.pdf\#page=9}{\textit{\color{black}Canonical
labeling of graphs}}, \emph{Proceedings of the 15th Annual ACM Symposium on Theory of
Computing} (STOC 1983), 171--183.

\bibitem{basor-ehrhardt}
Estelle L. Basor and Torsten Ehrhardt,
\href{https://files.ele-math.com/articles/oam-03-09.pdf}{\textit{\color{black}Determinant
computations for some classes of Toeplitz--Hankel matrices}},
\textit{Oper. Matrices} \textbf{3} (2009), 167--186.

\bibitem{beame-et-al}
Paul Beame, Guy Van den Broeck, Eric Gribkoff, and Dan Suciu,
\href{https://homes.cs.washington.edu/~suciu/file41_paper.pdf\#page=5}{\textit{\color{black}Symmetric
weighted first-order model counting}}, \emph{Proceedings of PODS} (2015), 313--328.

\bibitem{bedratyuk}
Leonid Bedratyuk and Anna Bedratyuk,
\href{https://arxiv.org/pdf/1512.06355\#page=5}{\textit{\color{black}A new formula for the
generating function of the numbers of simple graphs}}, C. R. Acad. Bulgare Sci. \textbf{69}
(2016), 259--268.

\bibitem{berkowitz}
Stuart J. Berkowitz,
\href{https://www.sciencedirect.com/science/article/pii/0020019084900188}{\textit{\color{black}On
computing the determinant in small parallel time using a small number of processors}},
Information Processing Letters \textbf{18} (1984), 147--150.

\bibitem{booth}
Kellogg S. Booth, \href{https://doi.org/10.1137/0207023}{\textit{\color{black}Isomorphism
testing for graphs, semigroups, and finite automata are polynomially equivalent problems}},
SIAM Journal on Computing \textbf{7} (1978), 273--279.

\bibitem{cruces}
Sergio Antonio Cruces \'{A}lvarez,
\href{https://personal.us.es/sergio/RESEARCH/proyecto.pdf\#page=38}{\textit{\color{black}M\'{e}todos
de estabilizaci\'{o}n \'{o}ptima para sistemas autorregresivos}}, Proyecto fin de carrera,
Universidad de Vigo (1994).

\bibitem{fu-lascoux}
Amy M. Fu and Alain Lascoux,
\href{https://doi.org/10.1016/j.laa.2006.08.018}{\textit{\color{black}A question of Muir and
Littlewood's products}}, Linear Algebra Appl. \textbf{420} (2007), 508--516.

\bibitem{gessel-li}
Ira Gessel and Ji Li,
\href{https://doi.org/10.1016/j.jcta.2010.03.009}{\textit{\color{black}Enumeration of
point-determining graphs}}, J. Combin. Theory Ser. A \textbf{118} (2011), 591--612.
\href{https://arxiv.org/pdf/0705.0042v2\#page=4}{arXiv:0705.0042v2}.

\bibitem{ikenmeyer-pak}
Christian Ikenmeyer and Igor Pak,
\href{https://doi.org/10.1109/FOCS54457.2022.00087}{\textit{\color{black}What is in
$\#\mathrm P$ and what is not?}}, \emph{Proceedings of the 63rd IEEE Symposium on
Foundations of Computer Science} (FOCS 2022), 860--871.
\href{https://arxiv.org/abs/2204.13149}{arXiv:2204.13149}.

\bibitem{kuzelka}
Ond\v{r}ej Ku\v{z}elka,
\href{https://arxiv.org/pdf/2608.30580v2\#page=11}{\textit{\color{black}Unary functions,
automorphisms, and unlabeled first-order model counting}},\newline
\href{https://arxiv.org/abs/2608.30580v2}{arXiv:2608.30580v2}~(2026).

\bibitem{mishna}
Marni Mishna,
\href{https://arxiv.org/pdf/math/0507249\#page=1}{\textit{\color{black}Automatic enumeration
of regular objects}}, J. Integer Seq. \textbf{10} (2007), Article 07.5.5.

\bibitem{oeis}
OEIS Foundation Inc., \href{https://oeis.org/A000088}{\textit{\color{black}Number of simple
graphs on $n$ unlabeled nodes}}, entry A000088 in \emph{The On-Line Encyclopedia of Integer
Sequences} (2026).

\bibitem{pak-icm}
Igor Pak, \href{https://arxiv.org/pdf/1803.06636\#page=4}{\textit{\color{black}Complexity
problems in enumerative combinatorics}}, \emph{Proceedings of the International Congress of
Mathematicians}, Rio de Janeiro, vol. 3 (2018), 3139--3166.

\bibitem{pak-interpretation}
Igor Pak,
\href{https://www.math.ucla.edu/~pak/papers/Polemic6-OPAC.pdf\#page=12}{\textit{\color{black}What
is a combinatorial interpretation?}}, in \emph{Open Problems in Algebraic Combinatorics},
American Mathematical Society (2024), 191--260.
\href{https://arxiv.org/abs/2209.06142}{arXiv:2209.06142}.

\bibitem{pak-xyz}
Igor Pak, \href{https://hexagonmath.org/pdf/2612.07319v1\#page=10}{\textit{\color{black}The
defect of the XYZ inequality is in $\#\mathrm P$}},
\href{https://hexagonmath.org/2612.07319v1}{Hexagon:2612.07319v1} (2026).

\bibitem{pak-robichaux}
Igor Pak and Colleen Robichaux,
\href{https://www.math.ucla.edu/~pak/papers/ConGap18.pdf\#page=20}{\textit{\color{black}Signed
combinatorial interpretations in algebraic combinatorics}}, Algebraic Combinatorics
\textbf{8} (2025), 495--519. \href{https://doi.org/10.5802/alco.413}{doi:10.5802/alco.413}.

\bibitem{pak-slonim}
Igor Pak and Zachary Slonim,
\href{https://arxiv.org/pdf/2612.28645v1\#page=6}{\textit{\color{black}Almost all Kronecker
coefficients have a combinatorial interpretation}},\newline
\href{https://arxiv.org/abs/2612.28645v1}{arXiv:2612.28645v1} (2026).

\bibitem{pak-zhang}
Igor Pak and Sylvester W. Zhang,
\href{https://arxiv.org/pdf/2612.26025\#page=2}{\textit{\color{black}Computational
complexity of counting I. Groups, graphs and orbits}}, \href{https://arxiv.org/abs/2612.26025}{arXiv:2612.26025} (2026).

\bibitem{uray}
M. J\'{a}nos Uray,
\href{https://arxiv.org/pdf/1910.13702v3\#page=9}{\textit{\color{black}Characterization of
expansive polynomials by special determinants}}, Publ. Math. Debrecen \textbf{98} (2021),
379--399. \href{https://doi.org/10.5486/PMD.2021.8898}{doi:10.5486/PMD.2021.8898}.
\href{https://arxiv.org/abs/1910.13702v3}{arXiv:1910.13702v3}.

\bibitem{valiant}
Leslie G. Valiant, \href{https://doi.org/10.1137/0208032}{\textit{\color{black}The
complexity of enumeration and reliability problems}}, SIAM Journal on Computing \textbf{8}
(1979), 410--421.

\bibitem{wilf}
Herbert S. Wilf, \href{https://doi.org/10.2307/2321713}{\textit{\color{black}What is an
Answer?}}, The American Mathematical Monthly \textbf{89} (1982), 289--292.

\bibitem{lee}
Troy Lee, \href{https://github.com/troyjlee/graph-iso-lean/tree/70d55e26b7fbf8a8725b5faf65c3372a2aa5c26a}{\textit{\color{black}Graph isomorphism in quasipolynomial time, in Lean}},
software, revision 70d55e26b7fb.

\bibitem{mathlib}
The Mathlib Community,
\href{https://github.com/leanprover-community/mathlib4}{\textit{\color{black}Mathlib, the
mathematical library for Lean 4}}, software, version 4.37.0, revision b19a33db3379.

\bibitem{cslib}
The CSLib Contributors, \href{https://github.com/leanprover/cslib}{\textit{\color{black}The
Lean Computer Science Library}}, software, revision 563b555c8d96.

\bibitem{cslib-frontier}
The CSLib Frontier Contributors,
\href{https://github.com/cslib-community/cslib-frontier}{\textit{\color{black}CSLib
Frontier}}, software, version 4.37.0, revision f0eaf35eb76b.
\end{thebibliography}
\end{document}